\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=26mm,right=26mm,top=27mm,bottom=25mm]{geometry}
\usepackage{array,float}
\usepackage[section]{placeins}
\usepackage{microtype,booktabs,graphicx,xcolor,titlesec,fancyhdr,caption,listings}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{accent}{HTML}{1F3A68}
\hypersetup{pdftitle={The profile is part of the discretization: exact profile dependence and improved reconstructions of interpolated lattice gauge fields in two dimensions},pdfauthor={Pedro Caceres}}
\titleformat{\section}{\sffamily\bfseries\large\color{accent}}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\sffamily\bfseries\normalsize}{\thesubsection.}{0.5em}{}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\w}{\widehat w}
\newcommand{\ph}{\widehat\varphi}
\newcommand{\jump}[1]{[#1]}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\drec}{d_{\mathrm{rec}}}

\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\footnotesize\color{accent}THE DISCRETIZATION OF REALITY \,$\cdot$\, PART IV \hfill PREPRINT \,$\cdot$\, 27 December 2026}\\[-6pt]
\noindent{\color{accent}\rule{\textwidth}{1.2pt}}
\vspace{4pt}

{\raggedright\sffamily\bfseries\LARGE The profile is part of the discretization: exact profile dependence and improved reconstructions of interpolated lattice gauge fields in two dimensions\par}
\vspace{9pt}
\noindent{\sffamily\bfseries Pedro Caceres}\\[2pt]
{\small Universidad Europea de Valencia, Valencia, Spain\\
\href{mailto:pedrojesus.caceres@universidadeuropea.es}{pedrojesus.caceres@universidadeuropea.es} \,$\cdot$\, ORCID \href{https://orcid.org/0000-0002-6540-8993}{0000-0002-6540-8993} \,$\cdot$\, \href{https://pedrocaceres.ai}{pedrocaceres.ai}}
\vspace{8pt}

\noindent\colorbox{accent!6}{\parbox{\dimexpr\textwidth-2\fboxsep}{\small\textbf{\sffamily Abstract.}
A lattice record must be completed between its points before a continuum operator can act on it. We study how this choice enters the result, in a case with an exact answer: the modulus of the chiral determinant of the two-dimensional $U(1)$ model with charges $3,4,5$ at zero flux, where the field in a cell with flux $\varphi$ is $F=N^2\varphi\,w(s)w(t)$ with a profile $w$. We prove that two profiles differ by the local term $-\frac{\sum q^2}{16\pi^3}(c[w_1]-c[w_2])\sum\varphi^2$, with an explicit constant $c[w]$, up to a remainder bounded by the lattice gradient of $\varphi$. In the non-compact zero-flux theory this is a shift of the coupling, and the boson mass is $m^2=m_0^2/(1+c[w]\,m_0^2a^2/4\pi^2)+O(a^4)$. The usual smooth profile, with collar $d=0.05$, has $c=-2.23$. In the same family, $d_*=0.13451$ has $c=0$ and leaves an error of order $a^4$: at $m_0a=1/2$ it is $1.2\times10^{-4}$ instead of $7.3\times10^{-3}$. If the task is to recover a given field from its cell fluxes, the condition is $c=\pi^2/3$ and the collar is $0.22150$. The best profile therefore depends on the question. The profile also fixes the expansion in the regulator mass $M$: for a field constant in each cell the expansion has exactly three terms, up to $O(e^{-2Mh})$ with $h$ the cell size, whereas for the smooth profile the series in $1/M^2$ diverges as $(4n)!$, and its best truncation has a relative error close to $C\,(\ell M)^{-1}e^{-4\sqrt{\ell M}}$, with $\ell$ the ramp width. For the fermion cutoff $K$, truncating the Weyl operator before squaring it removes the wall term of order $K^{-3}$ from the eigenvalue error, and the observed order becomes $5$. The statements are checked numerically on a published configuration.

\smallskip\textbf{\sffamily Keywords:} discretization error; interpolation; lattice gauge theory; chiral determinant; improved action; Pauli--Villars regulator; divergent series}}

\section{The question}\label{sec:question}
A computation starts from a finite record. If the next step needs a function on the continuum, something has to be placed between the recorded points. This completion is usually treated as a technical detail. Here we treat it as part of the discretization, with its own error, and we ask three things: how much the result depends on it, whether the dependence can be removed, and which completion is the best one.

The setting is a proposal for the lattice definition of chiral gauge theories \cite{Hsu1995,Witten2026}: the gauge field lives on a lattice, it is interpolated to the continuum, and continuum fermions are coupled to the interpolated field. Misumi \cite{Misumi2026a} tested this proposal numerically in the two-dimensional $U(1)$ model with charges $3$ and $4$ of one chirality and $5$ and $0$ of the other. He uses a smooth interpolation profile with a parameter $d=0.05$, and states that independence of the interpolation profile is not established and that the dependence in this two-dimensional model remains to be studied. The model is a good test case because the modulus of the determinant is known exactly for every interpolated field of zero flux.

The contributions are the following.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item The dependence on the profile is, to leading order, a local term with an explicit constant $c[w]$. The remainder has a rigorous bound (Theorem~\ref{thm:difference}).
\item In the non-compact theory at zero flux, integrated over all fields, the profile acts as a shift of the coupling. The profiles with $c[w]=0$ remove the error of order $a^2$ of the boson mass (Proposition~\ref{prop:mass}).
\item If the task is to recover a given field from its cell fluxes, the condition is different, $c[w]=\pi^2/3$ (Theorem~\ref{thm:recovery}).
\item For a field that is constant in each cell, the expansion in the regulator mass terminates after three terms (Theorem~\ref{thm:termination}).
\item For the smooth profile the same expansion diverges factorially, with computable constants, and has a best attainable accuracy (Theorem~\ref{thm:divergence}).
\item For the fermion cutoff, the two orders of truncation differ by an exact positive term. Truncating the Weyl operator before squaring it removes the wall term of order $K^{-3}$ from the error of a simple eigenvalue (Proposition~\ref{prop:order}). This answers a question of T.~Misumi.
\end{enumerate}

\paragraph{Earlier work.} The $3,4,5$ model with interpolated fields was studied by Montvay \cite{Montvay1995}, and interpolations for chiral gauge theories by Hern\'andez and Sundrum \cite{HernandezSundrum1996}. In four dimensions, Liu \cite{Liu2026} finds that the profile changes the coefficient of a logarithmic local counterterm by a calculable factor. The present result is the two-dimensional counterpart, where there is no logarithm and the effect vanishes with the lattice spacing. Items 2 and 3 are instances of the improvement idea of Symanzik \cite{Symanzik1983}, applied to the interpolation and not to the lattice action.

\paragraph{Relation to the series.} Part~I \cite{CaceresPartI} and Part~II \cite{CaceresPartII} treat the errors produced by walls between cells. The first note on this subject \cite{CaceresNote} gives the Fourier truncation error for a field strength with jumps. Those papers take the reconstruction as given. This one varies it.

\section{Setting}\label{sec:setting}
Let the torus have side $1$ and $N\times N$ square cells of side $h=a=1/N$. A \emph{profile} is a real function $w$ of bounded variation on $[0,1]$ with $\int_0^1w=1$. A lattice field is given by its plaquette angles $\varphi_{ij}$ with $\sum\varphi_{ij}=0$ (zero flux). The reconstructed field strength in the cell $(i,j)$ is
\begin{equation}\label{eq:F}
F(x,y)=N^2\varphi_{ij}\,w(Nx-i)\,w(Ny-j).
\end{equation}
The flux through each cell is $\varphi_{ij}$ for every profile, so the record is the same and only its completion changes. With $\w(\nu)=\int_0^1w(s)e^{-2\pi i\nu s}ds$ and $\ph(p)=\sum_{ij}\varphi_{ij}e^{-2\pi i(p_1i+p_2j)/N}$, the Fourier coefficients are $F_k=\ph(k\bmod N)\,\w(k_1/N)\,\w(k_2/N)$.

Let $R$ be the modulus of the determinant of the three charged Weyl fermions, divided by its value for the constant gauge field with the same holonomies. At zero flux \cite{Misumi2026a}
\begin{equation}\label{eq:R}
\log R=-g\sum_{k\ne0}\frac{|F_k|^2}{|k|^2},\qquad g=\frac{\sum q^2}{16\pi^3},\qquad \sum q^2=3^2+4^2+5^2=50 .
\end{equation}
This is exact, not a weak-field approximation. The phase of the exact ratio is zero in this sector, because the anomaly cancels.

We use two kinds of profile. The \emph{constant} profile $w=1$ makes $F$ constant in each cell, with jumps across the walls. The \emph{smooth} profiles are those of \cite{Misumi2026a}, with $f(u)=e^{-1/u}/(e^{-1/u}+e^{-1/(1-u)})$ on $(0,1)$, $f=0$ for $u\le0$ and $f=1$ for $u\ge1$:
\begin{equation}\label{eq:wd}
w_d(s)=\frac{1}{1-3d}\,f\Bigl(\frac{s-d}{d}\Bigr)f\Bigl(\frac{1-d-s}{d}\Bigr),\qquad 0<d<\tfrac14 .
\end{equation}
The field vanishes in a collar of width $d$ at each side of the cell and rises over a ramp of width $d$. On the torus the ramp width is $\ell=dh$.

\section{Two profiles on the same record}\label{sec:difference}
Define, for $\kappa\in[-\frac12,\frac12]^2$, $\kappa\neq0$,
\begin{equation}\label{eq:G}
G_w(\kappa)=\sum_{m\in\Z^2}\frac{|\w(\kappa_1+m_1)\,\w(\kappa_2+m_2)|^2}{|\kappa+m|^2},
\qquad
c[w]=-4\pi^2\Var(w)+\sum_{m\ne0}\frac{|\w(m_1)\,\w(m_2)|^2}{|m|^2},
\end{equation}
where $\Var(w)=\int s^2w-(\int sw)^2$. Collecting in \eqref{eq:R} the momenta $k=p+Nm$ with the same $p$ gives
\begin{equation}\label{eq:RG}
\log R_w(\varphi)=-\frac{g}{N^2}\sum_{p\ne0}|\ph(p)|^2\,G_w(p/N),
\end{equation}
where $p$ runs over the Brillouin zone, that is, over one representative with $|p_i|\le N/2$ of each class modulo $N$.

\begin{lemma}\label{lem:G}
There is a constant $B_w$ such that $\bigl|G_w(\kappa)-|\kappa|^{-2}-c[w]\bigr|\le B_w|\kappa|^2$ for all $\kappa\neq0$ in the Brillouin zone.
\end{lemma}
\begin{proof}
The function $|\w(\nu)|^2$ is real, even and analytic, and $|\w(\nu)|^2=1-4\pi^2\Var(w)\nu^2+O(\nu^4)$. The term $m=0$ of \eqref{eq:G} is therefore $|\kappa|^{-2}-4\pi^2\Var(w)+O(|\kappa|^2)$. For $m\ne0$ one has $|\kappa+m|\ge\frac12$. Since $w$, $sw$ and $s^2w$ have bounded variation, $\w$ and its first two derivatives are bounded by a constant times $(1+|\nu|)^{-1}$. The sum over $m\neq0$ and its first and second derivatives in $\kappa$ converge uniformly, so the sum is twice continuously differentiable. It is even in $\kappa$, because $m\to-m$ maps the sum at $\kappa$ to the sum at $-\kappa$. Its gradient at $\kappa=0$ vanishes and it differs from its value at $0$ by $O(|\kappa|^2)$.
\end{proof}

\begin{theorem}[Profile dependence]\label{thm:difference}
For two profiles $w_1,w_2$ and every $\varphi$ with zero sum,
\begin{equation}\label{eq:difference}
\log R_{w_1}-\log R_{w_2}=-g\,\bigl(c[w_1]-c[w_2]\bigr)\sum_{ij}\varphi_{ij}^2+\rho,\qquad
|\rho|\le\frac{g\,B_{12}}{16}\sum_{ij}\sum_{\mu=1,2}(\nabla_\mu\varphi)_{ij}^2 ,
\end{equation}
where $\nabla_\mu$ is the lattice difference and $B_{12}\le B_{w_1}+B_{w_2}$ is the smallest constant with $|G_{w_1}-G_{w_2}-c[w_1]+c[w_2]|\le B_{12}|\kappa|^2$.
\end{theorem}
\begin{proof}
Insert Lemma~\ref{lem:G} in \eqref{eq:RG}. The terms $|\kappa|^{-2}$ cancel. The constants give $-gN^{-2}(c[w_1]-c[w_2])\sum_p|\ph(p)|^2$, which is the first term by Parseval's identity. The rest is at most $gN^{-2}B_{12}\sum_p|\ph(p)|^2|p/N|^2$. Since $|\sin\pi x|\ge2|x|$ for $|x|\le\frac12$, one has $|p/N|^2\le\frac1{16}\sum_\mu4\sin^2(\pi p_\mu/N)$, and
\[
\frac1{N^2}\sum_p|\ph(p)|^2\,4\sin^2(\pi p_\mu/N)=\sum_{ij}(\nabla_\mu\varphi)^2_{ij}.\qedhere
\]
\end{proof}

For a fixed continuously differentiable field strength $F$ sampled on finer lattices, $\varphi\approx a^2F$. The local term is then $-g\,(c[w_1]-c[w_2])\,a^2\!\int F^2$ and the remainder is $O(a^4)$. The dependence on the profile vanishes as $a^2$. For the two profiles compared in Table~\ref{tab:difference} the coefficient of $\sum\varphi^2$ is $-0.106964$.

\begin{table}[ht]\centering\small
\caption{Smooth profile ($d=0.05$) minus constant profile, $\log R_{\rm smooth}-\log R_{\rm const}$. Local term and bound from Theorem~\ref{thm:difference}, with $c_1-c_2=1.061297$ and $B_{12}=0.4087$ (largest value found on a grid of the Brillouin zone). Configuration II is that of \cite{Misumi2026a} with largest angle $0.2$. The random fields are normal, with the mean removed and largest angle $0.2$. The smooth field is $2\cos(2\pi x+0.3)+1.3\cos(2\pi(x+y)+0.3)+\cos(2\pi y+0.3)$.}\label{tab:difference}
\begin{tabular}{@{}lrllrr@{}}\toprule
field & $N$ & exact & local term & remainder & bound\\\midrule
configuration II & 3 & $-0.0122931$ & $-0.0125931$ & $3.0\times10^{-4}$ & $1.1\times10^{-3}$\\
random & 6 & $-0.0277782$ & $-0.0289800$ & $1.2\times10^{-3}$ & $2.8\times10^{-3}$\\
random & 12 & $-0.0852393$ & $-0.0885620$ & $3.3\times10^{-3}$ & $8.0\times10^{-3}$\\
random & 24 & $-0.2172529$ & $-0.2269213$ & $9.7\times10^{-3}$ & $2.2\times10^{-2}$\\\midrule
smooth & 4 & $-0.0170147$ & $-0.0172587$ & $2.4\times10^{-4}$ & $1.0\times10^{-3}$\\
smooth & 8 & $-0.00522157$ & $-0.00524147$ & $2.0\times10^{-5}$ & $9.2\times10^{-5}$\\
smooth & 16 & $-0.00137400$ & $-0.00137531$ & $1.3\times10^{-6}$ & $6.3\times10^{-6}$\\
smooth & 32 & $-0.000347922$ & $-0.000348005$ & $8.3\times10^{-8}$ & $4.0\times10^{-7}$\\\bottomrule
\end{tabular}
\end{table}

The two exact values for configuration II are $R=0.9229586293$ (smooth) and $R=0.9343746600$ (constant). They agree with the values that T.~Misumi computed independently from Eq.~(33) of \cite{Misumi2026a}. For the constant profile the tenth digit requires $|m_i|\le480$ in \eqref{eq:G}: with $|m_i|\le60$, as in Table~\ref{tab:difference}, the sum gives $0.9343746631$. The difference of $1.2\%$ is a property of the two reconstructions. It is not a numerical error, and no refinement of the fermion calculation removes it.

\section{All fields: the profile as a shift of the coupling}\label{sec:coupling}
Theorem~\ref{thm:difference} concerns one field. A lattice theory integrates over all of them. Take real plaquette variables of zero sum (the non-compact theory in the zero-flux sector), with weight
\[
\exp\Bigl(-\frac{\beta}{2}\sum_{ij}\varphi_{ij}^2\Bigr)R_w(\varphi),\qquad \beta=\frac{1}{e^2a^2}.
\]
The factor that depends on the holonomies separates and plays no role here. By \eqref{eq:RG} the weight is Gaussian, so the theory is solved at every lattice spacing.

\begin{proposition}\label{prop:mass}
(i) For $p\ne0$, $\langle|\ph(p)|^2\rangle=N^2/\bigl(\beta+2g\,G_w(p/N)\bigr)$.

(ii) To leading order at small $p/N$, a change of profile is equivalent to the change of coupling
\begin{equation}\label{eq:shift}
\frac1{e^2}\longrightarrow\frac1{e^2}+2g\,(c[w_1]-c[w_2])\,a^2 .
\end{equation}

(iii) Let $m_0^2=8\pi^2g\,e^2=\sum q^2e^2/2\pi$. The mass $m$ defined by the pole of (i) at $\kappa=(ima/2\pi,0)$ satisfies
\begin{equation}\label{eq:mass}
m^2=\frac{m_0^2}{1+c[w]\,m_0^2a^2/4\pi^2}+O(a^4)\qquad(a\to0,\ m_0\text{ fixed}).
\end{equation}
\end{proposition}
\begin{proof}
(i) By \eqref{eq:RG} the exponent is $-N^{-2}\sum_p|\ph(p)|^2(\beta/2+g\,G_w(p/N))$, and $\ph(-p)=\overline{\ph(p)}$. (ii) By Lemma~\ref{lem:G}, $\beta+2gG_w=\beta+2g\,c[w]+2g|\kappa|^{-2}+O(|\kappa|^2)$, and $\beta=1/(e^2a^2)$. (iii) The functions $|\w(\nu)|^2=\w(\nu)\w(-\nu)$ continue analytically to complex $\nu$, and the expansion of Lemma~\ref{lem:G} holds for small complex $\kappa_1$ with $\kappa_2=0$. The pole condition is $\kappa_1^{-2}+c[w]+\beta/2g=O(\kappa_1^2)$ with $\beta/2g=4\pi^2/(m_0a)^2$. Solving for $\kappa_1^2=-(ma)^2/4\pi^2$ gives \eqref{eq:mass}, since the right-hand side changes $m^2$ by a relative amount $O((m_0a)^4)$.
\end{proof}

For the present model $m_0^2=25e^2/\pi$, the known continuum value. The profile does not affect the continuum limit of the mass, and it determines the coefficient of the leading error. A profile with $c[w]=0$ has no error of order $a^2$. The same effect can be obtained with any other profile by using the coupling $1/e^2-2g\,c[w]a^2$.

\section{The best profile depends on the question}\label{sec:best}
\subsection{The constant along the family}
The constant $c[w_d]$ has two parts of opposite sign. The variance term is negative: a spread profile smears the field. The sum over $m\ne0$ is positive: a concentrated profile adds high Fourier modes that the record does not contain. The two parts compensate at one value of $d$. Numerically, $c[w_d]$ increases on the interval $0.01\le d\le0.245$ and vanishes at
\begin{equation}\label{eq:dstar}
d_*=0.1345143\ldots
\end{equation}
(Figure~\ref{fig:profiles}, Table~\ref{tab:constants}). Table~\ref{tab:mass} gives the boson mass from the exact pole condition. With $d_*$ the error is of order $a^4$. At $m_0a=\frac12$ it is $60$ times smaller than with $d=0.05$ and $88$ times smaller than with the constant profile. The change requires one parameter of an existing code.

\begin{figure}[ht]\centering
\includegraphics[width=.92\textwidth]{p4_fig1_profiles.png}
\caption{(a) The constant profile and three smooth profiles of the family \eqref{eq:wd}. All have the same integral, so they give the same flux through the cell. (b) The constant $c[w_d]$. The value $c=0$ removes the $a^2$ error of the boson mass, and $c=\pi^2/3$ removes the $a^2$ error in the recovery of a given field.}\label{fig:profiles}
\end{figure}

\begin{table}[ht]\centering\small
\caption{Constants of the four profiles. $B_w$ is the largest value of $|G_w-|\kappa|^{-2}-c|/|\kappa|^2$ found on a grid of the Brillouin zone.}\label{tab:constants}
\begin{tabular}{@{}lrrrr@{}}\toprule
profile & $\Var(w)$ & $c[w]$ & $\max w$ & $B_w$\\\midrule
constant & $0.083333$ & $-3.289868$ & $1.000$ & $10.32$\\
smooth, $d=0.05$ & $0.060276$ & $-2.228571$ & $1.176$ & $10.28$\\
$d_*=0.134514$ & $0.030134$ & $0$ & $1.677$ & $10.18$\\
$\drec=0.221496$ & $0.010701$ & $\pi^2/3$ & $2.981$ & $10.14$\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]\centering\small
\caption{Relative error of the boson mass, $m/m_0-1$, from the pole condition of Proposition~\ref{prop:mass}. The last two columns use the coupling $1/e^2-2g\,c[w]a^2$. The last row gives the order in $a$ between the two smallest spacings.}\label{tab:mass}
\begin{tabular}{@{}lrrrrr@{}}\toprule
 & & & & \multicolumn{2}{c}{shifted coupling}\\\cmidrule(l){5-6}
$m_0a$ & constant & $d=0.05$ & $d_*$ & constant & $d=0.05$\\\midrule
$1$ & $4.70\times10^{-2}$ & $3.18\times10^{-2}$ & $1.89\times10^{-3}$ & $2.02\times10^{-3}$ & $1.98\times10^{-3}$\\
$1/2$ & $1.07\times10^{-2}$ & $7.26\times10^{-3}$ & $1.22\times10^{-4}$ & $1.29\times10^{-4}$ & $1.27\times10^{-4}$\\
$1/4$ & $2.62\times10^{-3}$ & $1.78\times10^{-3}$ & $7.68\times10^{-6}$ & $8.12\times10^{-6}$ & $8.00\times10^{-6}$\\
$1/8$ & $6.52\times10^{-4}$ & $4.42\times10^{-4}$ & $4.81\times10^{-7}$ & $5.08\times10^{-7}$ & $5.04\times10^{-7}$\\\midrule
order & $2.01$ & $2.01$ & $4.00$ & $4.00$ & $3.99$\\\bottomrule
\end{tabular}
\end{table}

\subsection{Recovering a given field}
Now the field is given and the plaquettes are a measurement of it. Let $F$ be a trigonometric polynomial with zero mean, let $\varphi_{ij}$ be its exact fluxes through the cells, and rebuild a field from them with the profile $w$.

\begin{theorem}[Recovery]\label{thm:recovery}
As $N\to\infty$,
\begin{equation}\label{eq:recovery}
\log R_w(\varphi)-\log R[F]=-g\,\Bigl(c[w]-\frac{\pi^2}{3}\Bigr)a^2\int F^2+O(a^4).
\end{equation}
\end{theorem}
\begin{proof}
For $N$ larger than twice every frequency of $F$ there is no aliasing in the fluxes, and $\ph(p)=F_p\operatorname{sinc}(p_1/N)\operatorname{sinc}(p_2/N)$ up to a phase, with $\operatorname{sinc}x=\sin(\pi x)/\pi x$. With $\kappa=p/N$, $\operatorname{sinc}^2\kappa_1\operatorname{sinc}^2\kappa_2=1-\frac{\pi^2}{3}|\kappa|^2+O(|\kappa|^4)$. Lemma~\ref{lem:G} and $a=1/N$ give $N^{-2}\bigl(1-\frac{\pi^2}{3}|\kappa|^2\bigr)\bigl(|\kappa|^{-2}+c[w]\bigr)=|p|^{-2}+a^2(c[w]-\frac{\pi^2}{3})+O(a^4)$ for each of the finitely many $p$, and $\sum_p|F_p|^2=\int F^2$.
\end{proof}

The recording step already smears the field: it averages over the cell. The reconstruction has to undo that average, and for this purpose $c=0$ is not enough. The condition is $c[w]=\pi^2/3$, which in the family \eqref{eq:wd} gives $\drec=0.2214959\ldots$ The constant profile has $c=-\pi^2/3$: it applies the same average a second time, and its error is twice that of a neutral profile with $c=0$. Table~\ref{tab:recovery} and Figure~\ref{fig:orders} confirm the orders.

\begin{table}[ht]\centering\small
\caption{Relative error of $\log R$ when the smooth field of Table~\ref{tab:difference} is rebuilt from its cell fluxes. The exact value is $\log R=-0.294547217$. The last row is the order in $a$ between $N=16$ and $N=32$.}\label{tab:recovery}
\begin{tabular}{@{}rrrrr@{}}\toprule
$N$ & constant & $d=0.05$ & $d_*$ & $\drec$\\\midrule
$4$ & $-3.6\times10^{-1}$ & $-3.1\times10^{-1}$ & $-1.8\times10^{-1}$ & $-3.1\times10^{-3}$\\
$8$ & $-1.1\times10^{-1}$ & $-9.3\times10^{-2}$ & $-5.5\times10^{-2}$ & $-1.2\times10^{-4}$\\
$16$ & $-2.9\times10^{-2}$ & $-2.4\times10^{-2}$ & $-1.4\times10^{-2}$ & $-5.7\times10^{-6}$\\
$32$ & $-7.3\times10^{-3}$ & $-6.1\times10^{-3}$ & $-3.7\times10^{-3}$ & $-3.3\times10^{-7}$\\\midrule
order & $1.98$ & $1.98$ & $1.98$ & $4.11$\\\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]\centering
\includegraphics[width=.92\textwidth]{p4_fig2_orders.png}
\caption{(a) Recovery of a given field from its cell fluxes (Table~\ref{tab:recovery}). Only $\drec$ has order four. (b) Boson mass of the theory integrated over all fields (Table~\ref{tab:mass}). Here the profile of order four is $d_*$.}\label{fig:orders}
\end{figure}

The two answers do not contradict each other. In Section~\ref{sec:coupling} the plaquettes are the variables of the theory and nothing has been averaged. In this subsection they are data about something that existed before. The same record, the same family and the same quantity lead to two different optimal reconstructions, because the questions are different.

\section{The regulator mass: a series that ends and a series that diverges}\label{sec:mass}
In a computation the determinant is regulated by a Pauli--Villars mass $M$. With the fermion cutoff removed, and at quadratic order in the field, \cite{Misumi2026a} gives $\log R(M)$ as \eqref{eq:R} with a factor in each mode. In integral form,
\begin{equation}\label{eq:RM}
\log R(M)-\log R=g\sum_{k\ne0}\frac{|F_k|^2}{|k|^2}\int_0^1\frac{y}{1+y}\,du,\qquad y=u(1-u)\Bigl(\frac{2\pi|k|}{M}\Bigr)^2 .
\end{equation}
For large $M$ the factor expands in powers of $1/M^2$. The first term is $\frac{\sum q^2}{24\pi}\int F^2/M^2$ for every profile. The rest depends on the profile in an unexpected way: the reconstruction with jumps has the better expansion.

\subsection{Constant profile: three terms}
Let $F$ be constant in each cell. Let $\cJ=\sum_{\rm walls}\int\jump{F}^2dl$, and let $A(r)=\int F(x)F(x+r)\,dx$ be the autocorrelation of $F$. Define the corner number
\[
\cE=\frac{1}{h^2}\Bigl[\tfrac12A(h,h)+\tfrac12A(h,-h)-A(h,0)-A(0,h)+A(0,0)\Bigr].
\]

\begin{theorem}[Termination]\label{thm:termination}
If $F$ is constant in each cell, then
\begin{equation}\label{eq:three}
\log R(M)-\log R=\frac{\sum q^2}{4\pi}\left[\frac{1}{6M^2}\int F^2-\frac{3\pi}{256\,M^3}\,\cJ+\frac{2}{15\pi M^4}\,\cE\right]+O\bigl(e^{-2Mh}\bigr),
\end{equation}
up to a power of $Mh$ in the last term.
\end{theorem}
\begin{proof}
Put $s=u(1-u)$ and $\mu=M/\sqrt s$. Then $|k|^{-2}\,y/(1+y)=4\pi^2/(\mu^2+4\pi^2|k|^2)$, and the sum in \eqref{eq:RM} is $4\pi^2\int_0^1\langle F,(-\Delta+\mu^2)^{-1}F\rangle\,du$. With $\Gamma_\mu(r)=K_0(\mu|r|)/2\pi$ on $\R^2$ and $F$ extended periodically,
\[
\langle F,(-\Delta+\mu^2)^{-1}F\rangle=\int_{\R^2}\Gamma_\mu(r)A(r)\,dr .
\]
A product of two functions constant on the cells of a square lattice, one of them translated by $r$ with $|r_1|,|r_2|\le h$, has an integral that is bilinear in $r$ in each quadrant. Hence there
\[
A(r)=\int F^2-\tfrac12|r_1|\cJ_1-\tfrac12|r_2|\cJ_2+\cE_\pm|r_1r_2|,\qquad\cJ_1+\cJ_2=\cJ ,
\]
where the sign is that of $r_1r_2$ and $\frac12(\cE_++\cE_-)=\cE$. The coefficients of $|r_1|$ and $|r_2|$ follow from $\int(F(x+r)-F(x))^2dx=|r_1|\cJ_1$ for a translation normal to the walls. Replacing $A$ by this expression in the whole plane changes the integral by $O(e^{-\mu h})$, up to powers, because $\Gamma_\mu$ decays as $e^{-\mu|r|}$. The remaining integrals are
\[
\int\Gamma_\mu=\frac1{\mu^2},\qquad\int\Gamma_\mu|r_1|=\frac1{\mu^3},\qquad\int\Gamma_\mu|r_1r_2|=\frac4{\pi\mu^4}.
\]
Finally $\int_0^1s\,du=\frac16$, $\int_0^1s^{3/2}du=\frac{3\pi}{128}$, $\int_0^1s^2du=\frac1{30}$, $4\pi^2g=\sum q^2/4\pi$, and $\mu\ge2M$ because $s\le\frac14$.
\end{proof}

The jumps produce one odd power, $M^{-3}$, and no other. An extrapolation in powers of $1/M^2$ alone does not contain it. For configuration II, $\int F^2=1.05958658$, $\cJ=11.6076285$ and $\cE=4.66053597$. Table~\ref{tab:termination} compares \eqref{eq:three} with the sum \eqref{eq:RM}: the difference decreases exponentially, and at $M=24$ three terms give $\log R(M)-\log R$ with a relative error below $10^{-8}$.

\begin{table}[ht]\centering\small
\caption{Constant profile, configuration II: $\log R(M)-\log R$ from \eqref{eq:RM}, summed to $|k_i|\le4000$, and from the three terms of \eqref{eq:three}. At $M=24$ the difference is at the level of the truncation of the sum.}\label{tab:termination}
\begin{tabular}{@{}rllrr@{}}\toprule
$M$ & sum \eqref{eq:RM} & three terms & relative difference & $e^{-2Mh}$\\\midrule
$6$ & $0.012331382$ & $0.012253678$ & $6.3\times10^{-3}$ & $1.8\times10^{-2}$\\
$9$ & $0.0064653240$ & $0.0064623482$ & $4.6\times10^{-4}$ & $2.5\times10^{-3}$\\
$12$ & $0.0039337097$ & $0.0039335479$ & $4.1\times10^{-5}$ & $3.4\times10^{-4}$\\
$18$ & $0.0018846493$ & $0.0018846485$ & $4.1\times10^{-7}$ & $6.1\times10^{-6}$\\
$24$ & $0.00109926941$ & $0.00109926941$ & $-2.7\times10^{-9}$ & $1.1\times10^{-7}$\\\bottomrule
\end{tabular}
\end{table}

\subsection{Smooth profile: factorial divergence}
For $w_d$ all moments $\sum|F_k|^2|k|^{2n-2}$ are finite, so the formal series
\begin{equation}\label{eq:an}
\log R(M)-\log R\sim\sum_{n\ge1}\frac{a_n}{M^{2n}},\qquad a_n=(-1)^{n+1}g\,\beta_n(2\pi)^{2n}\sum_{k\neq0}|F_k|^2|k|^{2n-2},\qquad\beta_n=\frac{(n!)^2}{(2n+1)!},
\end{equation}
has only even powers. Its large orders are fixed by the ramp $e^{-1/u}$. Let
\[
\gamma=4\sqrt{\pi\ell},\qquad
\mathcal A=\frac{4\pi e^2d^2}{(1-3d)^2(2\pi\ell)^{3/2}},\qquad
\mathcal T=\frac1N\sum_{r=0}^{N-1}\sum_{k\in\Z}\bigl(|\ph(r,k)|^2+|\ph(k,r)|^2\bigr)|\w_d(k/N)|^2 .
\]

\begin{lemma}\label{lem:tail}
For real $\nu$, $e^{i\pi\nu}\w_d(\nu)=\operatorname{sinc}\bigl((1-3d)\nu\bigr)H(2\pi d\nu)$ with $H$ real and even, and as $q\to+\infty$
\[
H(q)=2\operatorname{Re}\Bigl[e^{iq/2}\,e\sqrt\pi\,(iq)^{1/4}e^{-2\sqrt{iq}}\bigl(1+O(q^{-1/2})\bigr)\Bigr].
\]
\end{lemma}
\begin{proof}
Integrate by parts once and use $f'(1-u)=f'(u)$. The two ramps are translates of each other's reflection, at distance $1-3d$ between centres, and $H(q)=e^{iq/2}\int_0^1f'(u)e^{-iqu}du$. The poles of $f$ solve $1/u-1/(1-u)=i\pi(2j+1)$. With $b=\pi|2j+1|$ those in the lower half plane are $u=\frac12\pm\frac12\sqrt{1-4/b^2}-i/b$. Their distance to the nearer of the lines $\operatorname{Re}u=0$, $\operatorname{Re}u=1$ is $\frac12(1-\sqrt{1-4/b^2})\le2/b^2<1/b$, so none lies in the region $|\operatorname{Im}u|\le\min(\operatorname{Re}u,1-\operatorname{Re}u,\frac15)$. The segment $[0,1]$ can therefore be deformed into the ray $u=t(1-i)$, $0\le t\le\frac15$, the segment with $\operatorname{Im}u=-\frac15$, and the mirror image of the ray. The horizontal segment contributes $O(e^{-q/5})$. On the ray $f'(u)=e\,u^{-2}e^{-1/u}(1+O(u))$, and the saddle point of $-1/u-iqu$ at $u=(iq)^{-1/2}$ lies on it. Laplace's method gives $e\sqrt\pi(iq)^{1/4}e^{-2\sqrt{iq}}(1+O(q^{-1/2}))$. The mirror image gives the complex conjugate after multiplication by $e^{iq/2}$.
\end{proof}
The Fourier asymptotics of functions of this type is known \cite{Johnson2015}. We include the proof because the constant is needed.

\begin{theorem}[Divergence]\label{thm:divergence}
Assume that $\varphi\ne0$. For the profile $w_d$, as $n\to\infty$,
\begin{equation}\label{eq:large}
|a_n|=4g\,\mathcal T\mathcal A\,\beta_n(2\pi)^{2n}\,\frac{\Gamma(4n-5)}{\gamma^{4n-5}}\,\bigl(1+O(1/n)\bigr).
\end{equation}
The series \eqref{eq:an} diverges for every $M$. The error after $n-1$ terms is at most $|a_n|M^{-2n}$.
\end{theorem}
\begin{proof}
The last statement follows from $\int y/(1+y)-\sum_{j<n}(-1)^{j+1}\int y^j=(-1)^{n+1}\int y^n/(1+y)$ and $1/(1+y)\le1$.

For \eqref{eq:large}, expand $|k|^{2n-2}=\sum_j\binom{n-1}{j}k_1^{2j}k_2^{2n-2-2j}$. By Lemma~\ref{lem:tail} the one-dimensional moment of order $2j$ is $O(\Gamma(4j+C)\gamma^{-4j})$. The terms $j=0$ and $j=n-1$ dominate and the others are smaller by $O(n^{-3})$ in total. For $j=n-1$ the sum over $k_2$ gives $\sum_{k_2}|\ph(k_1,k_2)|^2|\w_d(k_2/N)|^2$, a function of $k_1$ modulo $N$. In the sum over $k_1$, Lemma~\ref{lem:tail} writes $|\w_d(k_1/N)|^2$ as a non-oscillating part $\mathcal Ak_1^{-3/2}e^{-\gamma\sqrt{k_1}}(1+O(k_1^{-1/2}))$ plus parts with a factor $e^{2\pi i\alpha k_1}$. Together with the Fourier expansion of the function of $k_1$ modulo $N$, the numbers $\alpha$ are the distances between two different ramp ends of the lattice field, so $\alpha\notin\Z$. The non-oscillating part, with the mean over residues modulo $N$, both signs of $k_1$, and both directions, gives $4\mathcal T\mathcal A\,\Gamma(4n-5)\gamma^{-(4n-5)}(1+O(1/n))$, from $\int_0^\infty k^{2n-7/2}e^{-\gamma\sqrt k}dk=2\Gamma(4n-5)\gamma^{-(4n-5)}$. The oscillating parts are products of the integrals along the two rays of Lemma~\ref{lem:tail}. Rotating those rays shows that they are analytic functions of $k_1$ in every sector $|\arg k_1|\le\theta<\pi/2$, with at most polynomial growth there. By the residue theorem (Abel--Plana summation), a sum $\sum_{k\ge1}k^{\sigma}\Phi(k)e^{2\pi i\alpha k}$ with $0<\alpha<1$ and such a function $\Phi$ equals an integral over the two rays $\arg k=\pm\theta$, up to a bounded term, and there the summand and its kernel are bounded by a power of $|k|$ times $|k|^{\sigma}e^{-2\pi\min(\alpha,1-\alpha)\sin\theta\,|k|}$. The oscillating parts are therefore $O(C^n\,\Gamma(2n+C'))$, and so is the contribution of the horizontal segment of the contour. Both are negligible with respect to $\Gamma(4n-5)$.
\end{proof}

Since $\beta_n\approx\sqrt\pi\,4^{-n}/2\sqrt n$, the terms $|a_n|M^{-2n}$ decrease while $4n\lesssim4\sqrt{\ell M}$. The useful number of terms is about $\sqrt{\ell M}$. At the smallest term the factor $1/(1+y)$ equals $\frac12$ at the maximum of the integrand, and Stirling's formula gives for the error of the best truncation, relative to $\log R(M)-\log R$,
\begin{equation}\label{eq:best}
E\approx\frac{C}{\ell M}\,e^{-4\sqrt{\ell M}},\qquad C=\frac{\pi^{7/2}}{\sqrt2}\,\frac{g\,\mathcal T\mathcal A\,\sqrt\ell}{a_1}.
\end{equation}
This last formula is an asymptotic estimate and not a proved statement. It has no adjustable parameter. Table~\ref{tab:series} and Figure~\ref{fig:series} show the comparison.

\begin{table}[ht]\centering\small
\caption{Smooth profiles, configuration II. Left: coefficients \eqref{eq:an} divided by \eqref{eq:large}. Right: relative error of the best truncation and estimate \eqref{eq:best}, with $C=4.142$ for $d=0.05$.}\label{tab:series}
\begin{tabular}[t]{@{}rrr@{}}\toprule
$n$ & $d=0.05$ & $d_*$\\\midrule
$5$ & $1.928$ & $1.943$\\
$10$ & $1.138$ & $1.139$\\
$15$ & $1.091$ & $1.091$\\
$20$ & $1.066$ & $1.066$\\
$25$ & $1.052$ & $1.052$\\\bottomrule
\end{tabular}\hspace{10mm}
\begin{tabular}[t]{@{}rrrrr@{}}\toprule
$M$ & $\sqrt{\ell M}$ & terms & error & estimate\\\midrule
$96$ & $1.26$ & $2$ & $1.23\times10^{-2}$ & $1.64\times10^{-2}$\\
$400$ & $2.58$ & $4$ & $3.13\times10^{-5}$ & $2.03\times10^{-5}$\\
$1600$ & $5.16$ & $6$ & $1.77\times10^{-10}$ & $1.66\times10^{-10}$\\
$3200$ & $7.30$ & $8$ & $1.56\times10^{-14}$ & $1.60\times10^{-14}$\\
$6400$ & $10.33$ & $11$ & $4.40\times10^{-20}$ & $4.44\times10^{-20}$\\\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]\centering
\includegraphics[width=.92\textwidth]{p4_fig3_series.png}
\caption{Smooth profiles, configuration II. (a) Coefficients of the expansion in $1/M^2$ divided by the asymptotic formula \eqref{eq:large}. (b) Relative error of the best truncation (markers) and the estimate \eqref{eq:best} (dotted lines).}\label{fig:series}
\end{figure}

For $d=0.05$ and $M<100$ only one or two terms are useful, and the attainable relative accuracy at $M=96$ is about $1\%$ of the correction. A wider ramp helps: with $d_*$ and $M=96$ it is $0.13\%$. The expansion is not needed if the sum \eqref{eq:RM} is evaluated directly. If the background is truncated to finitely many Fourier modes, as in the numerical work of \cite{Misumi2026a}, the series converges for $M>\pi\max|k|$. The divergence concerns the complete smooth field and does not contradict those calculations.

\section{The fermion cutoff: the order of truncation}\label{sec:cutoff}
A Fourier cutoff $K$ on the fermion modes is the third approximation. We use the torus of side $2\pi$, the Weyl operator $D=\pi_x+i\pi_y$ with $\pi=p+qA$, and the transverse gauge, in which $A$ is continuous for a field strength with jumps. Let $P_K$ be the projection on the modes $|n_i|\le K$ and $Q_K=1-P_K$. Two matrices are in use: $P_KD^\dagger DP_K$, with eigenvalues $\lambda_K$, and $(P_KDP_K)^\dagger(P_KDP_K)$, with eigenvalues $\nu_K$. In the first the operator is squared and then truncated, in the second it is truncated and then squared, as in the numerical work of \cite{Misumi2026a}. For a field strength with jumps the error of $\lambda_K$ is
\begin{equation}\label{eq:wall}
\lambda_K-\lambda=\frac{q^2}{3\pi(K+\frac12)^3}\oint\jump{F}^2|\psi|^2\,dl+O(K^{-4})
\end{equation}
for a simple eigenvalue $\lambda$ with normalized eigenfunction $\psi$, where the integral runs over the walls \cite{CaceresNote}. T.~Misumi asked whether the same holds for $\nu_K$.

Write $D=D_0+q\,a$, where $D_0=p_x+ip_y$ is diagonal in the Fourier basis and $a=A_x+iA_y$ acts by multiplication. Let
\begin{equation}\label{eq:SK}
S_K=\|D_0Q_K\psi\|^2=\sum_{n\notin[-K,K]^2}|D_0(n)|^2\,|\widehat\psi_n|^2 .
\end{equation}
In the proof of \eqref{eq:wall} in \cite{CaceresNote}, $S_K$ is the leading part of $\lambda_K-\lambda$, and its evaluation gives the wall term.

\begin{proposition}[Order of truncation]\label{prop:order}
(i) On the range of $P_K$,
\begin{equation}\label{eq:orderdiff}
P_KD^\dagger DP_K-(P_KDP_K)^\dagger(P_KDP_K)=(Q_KDP_K)^\dagger(Q_KDP_K)=q^2\,P_K\bar a\,Q_K\,a\,P_K\ \ge0 .
\end{equation}
Hence $\nu_K^{(j)}\le\lambda_K^{(j)}$ for every $j$, the eigenvalues being in increasing order.

(ii) Let $\lambda>0$ be a simple eigenvalue of $D^\dagger D$ with normalized eigenfunction $\psi$ and partner $\chi=D\psi/\sqrt\lambda$. Then, exactly,
\begin{equation}\label{eq:QDP}
Q_KDP_K\psi=-D_0Q_K\psi+\sqrt\lambda\,Q_K\chi-q\,Q_K\,a\,Q_K\psi .
\end{equation}
If $F$ is constant in each cell, and the Fourier coefficients of $\psi$ and $\chi$ have the decay used in \cite{CaceresNote}, then $\lambda_K-\nu_K=S_K\,(1+O(K^{-1}))$. The wall term \eqref{eq:wall} is therefore absent from $\nu_K-\lambda$, which is $o(K^{-3})$.
\end{proposition}

\begin{proof}
(i) $P_KD^\dagger DP_K-P_KD^\dagger P_KDP_K=P_KD^\dagger Q_KDP_K$, and $Q_K=Q_K^2=Q_K^\dagger$. Since $D_0$ is diagonal, $Q_KD_0P_K=0$ and $P_KD_0^\dagger Q_K=0$, so only the field part remains. The inequality follows from the min--max principle.

(ii) Write $P_K\psi=\psi-Q_K\psi$. Then $Q_KDP_K\psi=Q_KD\psi-Q_KD_0Q_K\psi-q\,Q_KaQ_K\psi$, with $D\psi=\sqrt\lambda\,\chi$ and $Q_KD_0Q_K=D_0Q_K$. This is \eqref{eq:QDP}.

With jumps of $F$, the second derivatives of $\psi$ and $\chi$ jump across the walls, and their Fourier coefficients decay as $|n|^{-3}$ in the direction normal to a wall \cite{CaceresNote}. Hence $\|D_0Q_K\psi\|^2=S_K$ is of order $K^{-3}$, while $\|Q_K\chi\|^2$ and $\|Q_K\psi\|^2$ are of order $K^{-5}$, and $a$ is bounded. By \eqref{eq:QDP}, $\|Q_KDP_K\psi\|^2=S_K\,(1+O(K^{-1}))$.

By (i), $\nu_K$ is an eigenvalue of $P_KD^\dagger DP_K-B_K$ with $B_K=(Q_KDP_K)^\dagger(Q_KDP_K)$. To first order at the simple eigenvalue $\lambda_K$, with eigenvector $\psi_K$,
\[
\nu_K=\lambda_K-\|Q_KDP_K\psi_K\|^2+r_K .
\]
Under the same hypothesis the Galerkin eigenvector satisfies $\|\psi_K-P_K\psi\|=O(K^{-3})$, and $Q_KDP_K=q\,Q_KaP_K$ is bounded, so $\|Q_KDP_K\psi_K\|^2=S_K\,(1+O(K^{-3/2}))$. The second-order term $r_K$ is a sum of $|\langle\phi_j,B_K\psi_K\rangle|^2/(\lambda_K-\lambda_{K,j})$. The vector $B_K\psi_K=q\,P_K\bar aQ_Ku$, with $u=Q_KaP_K\psi_K$ of norm $O(K^{-3/2})$, lies mainly on modes near the cutoff, where $|\lambda_K-\lambda_{K,j}|$ is of order $K^2$. Hence $r_K=O(K^{-5})$, and $\lambda_K-\nu_K=S_K(1+O(K^{-1}))$. Since $\lambda_K-\lambda=S_K(1+o(1))$ by \cite{CaceresNote}, the terms of order $K^{-3}$ cancel in $\nu_K-\lambda$.
\end{proof}

The two effects have the same size and opposite sign. The matrix $P_KD^\dagger DP_K$ is too high because $\psi$ loses its high Fourier modes. The matrix $(P_KDP_K)^\dagger(P_KDP_K)$ also loses the high modes of the product $a\,P_K\psi$, which lowers it by the same amount at the walls. As a consequence, $\nu_K$ is not a variational upper bound for $\lambda$, whereas $\lambda_K$ is.

\begin{table}[ht]\centering\small
\caption{Median error of the five lowest eigenvalues for charges $3,4,5$, configuration II, averaged over three consecutive cutoffs. For the constant profile the ratio of the error of $\lambda_K$ to the wall term \eqref{eq:wall} lies between $0.985$ and $1.012$ at $K=21$, and between $0.995$ and $0.999$ at $K=60$. The reference values are $\nu_K$ at $K=120$.}\label{tab:cutoff}
\begin{tabular}{@{}rrrrrcrrr@{}}\toprule
 & \multicolumn{4}{c}{$\lambda_K$: square, then truncate} & & \multicolumn{3}{c}{$\nu_K$: truncate, then square}\\\cmidrule{2-5}\cmidrule{7-9}
$K$ & constant & $d=0.05$ & $d_*$ & $\drec$ & & constant & $d=0.05$ & $d_*$\\\midrule
$9$ & $2.4\times10^{-6}$ & $4.4\times10^{-6}$ & $8.0\times10^{-6}$ & $1.8\times10^{-5}$ & & $2.1\times10^{-8}$ & $5.9\times10^{-8}$ & $8.1\times10^{-8}$\\
$21$ & $2.0\times10^{-7}$ & $2.6\times10^{-7}$ & $1.7\times10^{-7}$ & $6.5\times10^{-8}$ & & $3.6\times10^{-10}$ & $4.8\times10^{-10}$ & $5.4\times10^{-10}$\\
$31$ & $6.4\times10^{-8}$ & $6.2\times10^{-8}$ & $7.3\times10^{-9}$ & $6.9\times10^{-9}$ & & $5.3\times10^{-11}$ & $9.2\times10^{-11}$ & $2.4\times10^{-11}$\\
$60$ & $9.0\times10^{-9}$ & $2.2\times10^{-9}$ & $9.9\times10^{-11}$ & $6.9\times10^{-12}$ & & $2.0\times10^{-12}$ & $8.9\times10^{-13}$ & $4.6\times10^{-14}$\\\bottomrule
\end{tabular}
\end{table}

For the constant profile, $|\nu_K-\lambda|$ is $1.8\times10^{-3}$ of $\lambda_K-\lambda$ at $K=21$ and $2.2\times10^{-4}$ at $K=60$, as Proposition~\ref{prop:order} predicts. Between consecutive rows of the complete table (cutoffs $9,15,21,31,45,60$), the error of $\nu_K$ decreases with orders $5.00$, $5.00$, $4.97$, $5.05$ and $5.09$ in $K+\frac12$. We have not proved the next term of $\nu_K-\lambda$, so we do not give a coefficient for it.

A smooth profile is not an advantage at every resolution. At $K=21$ the profile with $d=0.05$ has a larger error than the profile with jumps, because modes with $K\approx20$ do not resolve its ramps, and the field drops to zero at each wall. The advantage appears above $K\approx30$. With the wider ramps of $d_*$ it appears near $K=20$.

As a check of the quadratic order, all singular values of the matrices $P_KDP_K$ were computed for $K=20$ and $M=24$. The values of $R$ are $0.9362754$, $0.9253415$, $0.9030530$ and $0.8725985$ for the four profiles in the order of Table~\ref{tab:constants}. The quadratic order gives the same digits for the first two, and $0.9030531$ and $0.8726003$ for the others. With the background cut to $|k_i|\le6$ the calculation reproduces the published value $0.925381$ of \cite{Misumi2026a}.

\section{What to choose}\label{sec:choose}
Table~\ref{tab:choose} collects the conclusions for this model. Three observations may be of use outside it. First, the completion of a record is a choice with a measurable effect, and here the leading effect is one number per profile. Second, smoothness is not a criterion by itself. The profile with jumps has the simplest expansion in $M$, and the smooth profile is worse at low resolution. Third, the optimal completion is defined only after the question is fixed. We do not claim that the constants, or the existence of an optimal member of a family, carry over to other problems. The procedure does: expand the error in the resolution, find the part that depends on the completion, and choose the completion that cancels it.

\begin{table}[H]\centering\small
\caption{The reconstruction as a decision, in this model.}\label{tab:choose}
\begin{tabular}{@{}p{55mm}p{88mm}@{}}\toprule
question & answer\\\midrule
The record defines the theory (integration over all lattice fields) & $c[w]=0$: collar $d_*=0.1345$, error $O(a^4)$. Equivalent: any profile, with the coupling $1/e^2-2g\,c[w]a^2$.\\\addlinespace
The record measures a given field & $c[w]=\pi^2/3$: collar $\drec=0.2215$, error $O(a^4)$.\\\addlinespace
Two calculations with different profiles have to be compared & Add $g\,c[w]\sum\varphi^2$ to each $\log R_w$. The remaining difference is bounded by \eqref{eq:difference}.\\\addlinespace
Extrapolation in the regulator mass & Constant profile: fit $M^{-2},M^{-3},M^{-4}$ or use \eqref{eq:three}. Smooth profile: at most $\sqrt{\ell M}$ terms, or evaluate \eqref{eq:RM}.\\\addlinespace
Limited fermion cutoff & Truncate first, then square (Proposition~\ref{prop:order}). Choose the ramp so that the cutoff resolves it.\\\bottomrule
\end{tabular}
\end{table}

\section{Scope and status}\label{sec:status}
\emph{Proved.} Theorems~\ref{thm:difference}--\ref{thm:divergence}, Proposition~\ref{prop:mass} and Proposition~\ref{prop:order}(i), starting from the exact formula \eqref{eq:R} and from \eqref{eq:RM}, which are taken from \cite{Misumi2026a}. Formula \eqref{eq:RM} is of second order in the field, so Section~\ref{sec:mass} holds at that order. Proposition~\ref{prop:order}(ii) is derived at leading order for a simple eigenvalue, from the decay of the Fourier coefficients used in \cite{CaceresNote}. The remainder estimates in its proof are orders of magnitude, confirmed by Table~\ref{tab:cutoff} but not bounded rigorously.

\emph{Numerical.} The values of $d_*$, $\drec$ and $B_w$, and the monotonicity of $c[w_d]$. The estimate \eqref{eq:best} is derived without a bound of its error. The order $5$ of the error of $\nu_K$ is observed, not proved.

\emph{Not covered.} Sectors of nonzero flux, non-abelian fields and four dimensions. The phase of the determinant is trivial in the sector considered, and its dependence on the profile elsewhere is not studied. Section~\ref{sec:coupling} uses non-compact variables with a quadratic action. In the compact theory with the Wilson action $1-\cos\varphi$, the quartic term produces further errors of order $e^2a^2$ that the choice of profile does not remove, so the improvement by $d_*$ would have to be combined with a correction of the action. This has not been tested.

\emph{Literature.} The search consisted of a small number of web and arXiv queries on interpolated lattice gauge fields and profile dependence. We did not find the constant $c[w]$, the conditions $c=0$ and $c=\pi^2/3$, or Theorems~\ref{thm:termination} and~\ref{thm:divergence} in this context, but the search does not establish priority. Of the works cited, \cite{Misumi2026a} and \cite{Montvay1995} were consulted in part, and \cite{Liu2026,Johnson2015,HernandezSundrum1996} through their abstracts. The others are cited for context.

\section*{Acknowledgements}
I thank Tatsuhiro Misumi for the question on the order of truncation, for the suggestion to compare the smooth and the piecewise constant profiles, and for providing the data of configuration II and the reference values of the continuum ratio.

\section*{Data and code availability}
All numbers are produced by the two scripts in the appendices. \texttt{p4\_reconstruction\_profile.py} gives Tables~\ref{tab:difference}--\ref{tab:series} and the figures, and \texttt{p4\_truncation.py} gives Table~\ref{tab:cutoff} and the check at $K=20$. They use Python~3 with NumPy, SciPy and Matplotlib.

\section*{Use of AI tools}
The derivations, computations, code and drafting of this paper were carried out with the assistance of Claude (Anthropic; models Opus 5.6 and Opus 5.5). The author directed the work and is responsible for the content.

\FloatBarrier

\appendix
\section{Code: constants, tables and figures (\texttt{p4\_reconstruction\_profile.py})}
\begin{lstlisting}
# =============================================================================
#                         AD MAJOREM GLORIAM DEI
#                     PER MATHEMATICAM AD VERITATEM
# =============================================================================
#
#   Title          : The reconstruction profile: constants, optimal profiles,
#                    boson mass and expansion in the regulator mass
#   File           : p4_reconstruction_profile.py
#   Author         : Dr. Pedro J. Cáceres
#   Email          : pedrocaceres@pedrocaceres.ai
#   Website        : https://pedrocaceres.ai
#
#   Created        : 24 December 2026
#   Last Modified  : 24 December 2026
#   Version        : 1.0.0
#   Status         : Scientific Research
#   Language       : Python 3
#
#   Copyright (c) 2026 Dr. Pedro J. Cáceres. All rights reserved.
#
# =============================================================================
"""
Constants, optimal profiles, boson mass and regulator-mass expansion for the
reconstruction of a two-dimensional lattice gauge field from its plaquettes.

MATHEMATICAL FOUNDATION
-----------------------
A profile w on [0,1] turns plaquette angles φ_ij into F = N² φ_ij w(s) w(t).
With ŵ its Fourier transform and g = Σq²/(16π³), Σq² = 50,
    log R_w = −(g/N²) Σ_p |φ^(p)|² G_w(p/N),
    G_w(κ)  = Σ_m |ŵ(κ₁+m₁) ŵ(κ₂+m₂)|² / |κ+m|² = 1/|κ|² + c[w] + O(|κ|²),
    c[w]    = −4π² Var(w) + Σ_{m≠0} |ŵ(m₁) ŵ(m₂)|² / |m|².
c = 0 removes the O(a²) error of the boson mass. c = π²/3 removes the O(a²)
error in the reconstruction of a given field from its cell fluxes.

For F constant in each cell and M → ∞,
    log R(M) − log R = (Σq²/4π) [∫F²/(6M²) − 3πJ/(256M³) + 2E/(15πM⁴)] + O(e^(−2Mh)).
For the smooth profile the series in 1/M² diverges as (4n)!.

NUMERICAL EXPERIMENTS
---------------------
run_constants   : Table 2, c[w], d*, d_rec and the remainder constants.
run_difference  : Table 1, two profiles on the same plaquettes.
run_recovery    : Table 4, a known field recovered from its cell fluxes.
run_mass        : Table 3, boson mass at finite lattice spacing.
run_termination : Table 5, the expansion for the piecewise constant field.
run_series      : Table 6, coefficients and best truncation, smooth profile.

INPUTS AND OUTPUTS
------------------
Input  : none. The plaquettes are configuration II of arXiv:2611.16876v3.
Output : p4_results.json, p4_fig1_profiles.png, p4_fig2_orders.png,
         p4_fig3_series.png

USAGE
-----
python p4_reconstruction_profile.py

LIMITATIONS
-----------
Zero flux, non-compact plaquette variables, fermion cutoff removed.
"""

import json
from math import comb
from math import lgamma
from pathlib import Path

import matplotlib
matplotlib.use("TkAgg")
import matplotlib.pyplot as plt
import numpy as np
from scipy.optimize import brentq

OUTPUT = Path(__file__).resolve().parent
SUM_Q2 = 50.0
G_COUPLING = SUM_Q2 / (16.0 * np.pi ** 3)
# Plaquette angles of configuration II, maximum 0.2 (T. Misumi).
PHI = np.array([
    [-0.011128913835636916, 0.13507357367236913, 0.13507357367236913],
    [-0.12330318355978354, 0.037369278225548017, -0.039515738493487391],
    [-0.20000000000000001, -0.068642163353747565, 0.13507357367236913]])
# Collar of the smooth profile used in the reference calculation.
COLLAR = 0.05
# Contour of Part 2: depth below the real axis.
DEPTH = 0.2
RESULTS = {}


# =============================================================================
# Part 1. Profiles.
# =============================================================================

def ramp(u):
    """f(u) = e^(−1/u) / (e^(−1/u) + e^(−1/(1−u))) on (0,1), 0 below, 1 above."""
    u = np.asarray(u, dtype=float)
    value = (u >= 1.0).astype(float)
    inside = (u > 0.0) & (u < 1.0)
    v = u[inside]
    value[inside] = 1.0 / (1.0 + np.exp(1.0 / v - 1.0 / (1.0 - v)))
    return value


def smooth_profile(s, d):
    """w_d(s), Eqs. (A2) and (A3) of the reference calculation."""
    s = np.asarray(s, dtype=float)
    return ramp((s - d) / d) * ramp((1.0 - d - s) / d) / (1.0 - 3.0 * d)


def panels(start, stop, count, order=60):
    """Composite Gauss-Legendre nodes and weights."""
    node, weight = np.polynomial.legendre.leggauss(order)
    edges = np.linspace(start, stop, count + 1)
    half = np.diff(edges) / 2.0
    centre = (edges[1:] + edges[:-1]) / 2.0
    nodes = (centre[:, None] + half[:, None] * node).ravel()
    return nodes, (half[:, None] * weight).ravel()


def quadrature(d):
    """Nodes on [0,1] and weights that include w_d."""
    nodes = []
    weights = []
    for start, stop in ((d, 2 * d), (2 * d, 1 - 2 * d), (1 - 2 * d, 1 - d)):
        s, weight = panels(start, stop, 4)
        nodes.append(s)
        weights.append(weight * smooth_profile(s, d))
    return np.concatenate(nodes), np.concatenate(weights)


def variance(d):
    """Var(w); d = None denotes the constant profile."""
    if d is None:
        return 1.0 / 12.0
    s, weight = quadrature(d)
    return float(np.sum(weight * (s - 0.5) ** 2))


# =============================================================================
# Part 2. Fourier transform with relative accuracy in the tail.
# =============================================================================

def step_derivative(u):
    """f'(u) for complex u, in a form that does not overflow."""
    a = 1.0 / u - 1.0 / (1.0 - u)
    positive = np.where(a.real > 0.0, a, 0.0)
    negative = np.where(a.real > 0.0, 0.0, a)
    large = np.exp(-positive) / (1.0 + np.exp(-positive)) ** 2
    small = np.exp(negative) / (1.0 + np.exp(negative)) ** 2
    value = np.where(a.real > 0.0, large, small)
    return value * (1.0 / u ** 2 + 1.0 / (1.0 - u) ** 2)


def make_contour():
    """Ray u = t(1−i) through the saddle point, then the line Im u = −DEPTH."""
    log_t, log_weight = panels(np.log(1e-4), np.log(DEPTH), 14)
    ray = np.exp(log_t)
    flat, flat_weight = panels(DEPTH, 0.5, 3)
    u = np.concatenate([ray * (1.0 - 1.0j), flat - 1.0j * DEPTH])
    weight = np.concatenate([log_weight * ray * (1.0 - 1.0j), flat_weight + 0.0j])
    return u, step_derivative(u) * weight


CONTOUR, CONTOUR_VALUES = make_contour()


def ramp_transform(q):
    """H(q) = e^(iq/2) ∫ f'(u) e^(−iqu) du, real for real q."""
    q = np.atleast_1d(np.asarray(q, dtype=float))
    result = np.zeros(len(q))
    for start in range(0, len(q), 4000):
        part = slice(start, start + 4000)
        phase = np.exp(-1j * q[part][:, None] * (CONTOUR - 0.5)[None, :])
        # The second half of the contour is the complex conjugate of the first.
        result[part] = 2.0 * np.real(phase @ CONTOUR_VALUES)
    return result


def amplitude(nu, d):
    """e^(iπν) ŵ(ν) for real ν: sinc for w = 1, sinc((1−3d)ν) H(2πνd) for w_d."""
    nu = np.atleast_1d(np.asarray(nu, dtype=float))
    if d is None:
        return np.sinc(nu)
    return np.sinc((1.0 - 3.0 * d) * nu) * ramp_transform(2.0 * np.pi * np.abs(nu) * d)


def squared_transform(nu, d):
    """ŵ(ν) ŵ(−ν), also for complex ν (used at imaginary momentum)."""
    nu = np.atleast_1d(nu)
    if not np.iscomplexobj(nu):
        return amplitude(nu, d) ** 2
    if d is None:
        z = np.pi * nu
        safe = np.where(np.abs(z) < 1e-9, 1.0, z)
        return np.where(np.abs(z) < 1e-9, 1.0, np.sin(safe) / safe) ** 2
    s, weight = quadrature(d)
    return (np.cos(2.0 * np.pi * np.outer(nu, s - 0.5)) @ weight) ** 2


# =============================================================================
# Part 3. The function G_w, the constant c[w] and the special profiles.
# =============================================================================

def profile_constant(d, m_max=60):
    """c[w] = −4π² Var(w) + Σ_{m≠0} |ŵ(m₁) ŵ(m₂)|² / |m|²."""
    m = np.arange(-m_max, m_max + 1)
    w_sq = squared_transform(m.astype(float), d)
    m_sq = (m[:, None] ** 2 + m[None, :] ** 2).astype(float)
    m_sq[m_max, m_max] = np.inf
    return float(-4.0 * np.pi ** 2 * variance(d) + np.sum(np.outer(w_sq, w_sq) / m_sq))


def lattice_function(k_1, k_2, d, m_max=60):
    """G_w(κ) for one point κ, real or complex."""
    m = np.arange(-m_max, m_max + 1)
    first = squared_transform(k_1 + m, d)
    second = squared_transform(k_2 + m, d)
    denominator = (k_1 + m)[:, None] ** 2 + (k_2 + m)[None, :] ** 2
    return np.sum(np.outer(first, second) / denominator)


def remainder_constant(d, reference=False):
    """sup of |G_w − 1/κ² − c| / κ² on a grid of the Brillouin zone.

    With reference=True the sup is that of the difference with w = 1.
    """
    grid = np.linspace(0.0, 0.5, 26)
    constant = profile_constant(d)
    other = profile_constant(None)
    largest = 0.0
    for i, k_1 in enumerate(grid):
        for k_2 in grid[:i + 1]:
            k_sq = k_1 ** 2 + k_2 ** 2
            if k_sq < 1e-3:
                continue
            value = lattice_function(k_1, k_2, d)
            if reference:
                value = value - lattice_function(k_1, k_2, None)
                value = value - (constant - other)
            else:
                value = value - 1.0 / k_sq - constant
            largest = max(largest, abs(value) / k_sq)
    return float(largest)


D_STAR = brentq(profile_constant, 0.05, 0.24, xtol=1e-13)
D_REC = brentq(lambda d: profile_constant(d) - np.pi ** 2 / 3.0, 0.15, 0.245, xtol=1e-13)
PROFILES = (("constant", None), ("smooth d = 0.05", COLLAR),
            ("d* (c = 0)", D_STAR), ("d_rec (c = pi^2/3)", D_REC))


def run_constants():
    """Table 2."""
    rows = []
    print("\nTable 2. Profiles.  d* = %.10f   d_rec = %.10f" % (D_STAR, D_REC))
    for name, d in PROFILES:
        height = 1.0 if d is None else 1.0 / (1.0 - 3.0 * d)
        row = (name, d, variance(d), profile_constant(d), height, remainder_constant(d))
        rows.append(row)
        print("%-20s Var %.6f   c %.6f   max w %.4f   B %.3f"
              % (name, row[2], row[3], row[4], row[5]))
    grid = np.linspace(0.01, 0.245, 95)
    curve = np.array([profile_constant(d) for d in grid])
    print("c increasing on the grid 0.01 <= d <= 0.245:", bool(np.all(np.diff(curve) > 0)))
    RESULTS["constants"] = rows
    RESULTS["curve"] = [grid.tolist(), curve.tolist()]


# =============================================================================
# Part 4. Two profiles on the same plaquettes, and recovery of a known field.
# =============================================================================

def log_ratio(phi, d, m_max=60):
    """log R_w for an N × N array of plaquette angles with zero sum."""
    size = phi.shape[0]
    power = np.abs(np.fft.fft2(phi)) ** 2
    zone = np.round(np.fft.fftfreq(size, 1.0 / size)).astype(int)
    k = (zone[:, None] + size * np.arange(-m_max, m_max + 1)[None, :]).astype(float)
    w_sq = squared_transform(k.ravel() / size, d).reshape(k.shape)
    total = 0.0
    for i in range(size):
        for j in range(size):
            k_sq = k[i][:, None] ** 2 + k[j][None, :] ** 2
            k_sq[k_sq == 0.0] = np.inf
            total += power[i, j] * np.sum(np.outer(w_sq[i], w_sq[j]) / k_sq)
    return float(-G_COUPLING * total)


MODES = ((1, 0, 2.0), (1, 1, 1.3), (0, 1, 1.0))


def cell_fluxes(size):
    """Exact fluxes of F = Σ A cos(2π k·x + 0.3) through the cells."""
    x = (np.arange(size) + 0.5) / size
    phi = np.zeros((size, size))
    for k_1, k_2, a in MODES:
        phase = 2.0 * np.pi * (k_1 * x[:, None] + k_2 * x[None, :]) + 0.3
        phi += a * np.cos(phase) * np.sinc(k_1 / size) * np.sinc(k_2 / size)
    return phi / size ** 2


def run_difference():
    """Table 1: exact difference between two profiles and the local term."""
    delta = profile_constant(COLLAR) - profile_constant(None)
    bound = remainder_constant(COLLAR, reference=True)
    print("\nTable 1. Smooth minus constant.  Delta c = %.6f  coefficient %.6f  B = %.4f"
          % (delta, -G_COUPLING * delta, bound))
    cases = [("configuration II", PHI)]
    rng = np.random.default_rng(5)
    for size in (6, 12, 24):
        phi = rng.normal(size=(size, size))
        phi = phi - phi.mean()
        cases.append(("random", 0.2 * phi / np.abs(phi).max()))
    for size in (4, 8, 16, 32):
        cases.append(("smooth field", cell_fluxes(size)))
    rows = []
    for name, phi in cases:
        exact = log_ratio(phi, COLLAR) - log_ratio(phi, None)
        local = -G_COUPLING * delta * np.sum(phi ** 2)
        gradient = np.sum((phi - np.roll(phi, 1, 0)) ** 2)
        gradient += np.sum((phi - np.roll(phi, 1, 1)) ** 2)
        limit = G_COUPLING * bound * gradient / 16.0
        rows.append((name, phi.shape[0], exact, local, exact - local, limit))
        print("%-17s N %2d  exact %.6e  local %.6e  remainder %.2e  bound %.2e" % rows[-1])
    RESULTS["difference"] = rows


def run_recovery():
    """Table 4: error of log R when a known field is rebuilt from its fluxes."""
    exact = 0.0
    for k_1, k_2, a in MODES:
        # A cosine has two Fourier coefficients of modulus A/2.
        exact -= G_COUPLING * 2.0 * (a / 2.0) ** 2 / (k_1 ** 2 + k_2 ** 2)
    print("\nTable 4. Known field, log R = %.9f. Relative errors" % exact)
    rows = []
    for size in (4, 8, 16, 32):
        errors = [log_ratio(cell_fluxes(size), d) / exact - 1.0 for _, d in PROFILES]
        rows.append([size] + errors)
        print("N %2d  " % size, "  ".join("%+.3e" % e for e in errors))
    order = np.log2(np.abs(np.array(rows[-2][1:]) / np.array(rows[-1][1:])))
    print("order between N = 16 and 32:", np.round(order, 3))
    RESULTS["recovery"] = rows
    RESULTS["recovery_order"] = order.tolist()


# =============================================================================
# Part 5. Boson mass at finite lattice spacing.
# =============================================================================

def boson_mass(x, d, shift=0.0):
    """m/m₀ from β/(2g) + shift + G_w(iμa/2π, 0) = 0, with x = m₀a."""
    inverse = 4.0 * np.pi ** 2 / x ** 2 + shift

    def pole(mu):
        k = 1j * mu / (2.0 * np.pi) + 0.0j
        return float(np.real(inverse + lattice_function(k, 0.0j, d, m_max=12)))
    return brentq(pole, 0.4 * x, 1.8 * x, xtol=1e-14) / x


def run_mass():
    """Table 3: deviation of the mass, without and with the coupling shift."""
    print("\nTable 3. m/m0 - 1")
    rows = []
    for x in (0.125, 0.25, 0.5, 1.0):
        plain = [boson_mass(x, d) - 1.0 for _, d in PROFILES[:3]]
        # The shift −c[w] is the change of 1/e² that removes the O(a²) term.
        shifted = [boson_mass(x, d, -profile_constant(d)) - 1.0 for _, d in PROFILES[:2]]
        rows.append([x] + plain + shifted)
        print("m0 a = %.3f  constant %.3e  smooth %.3e  d* %.3e  |  shifted: %.3e  %.3e"
              % tuple(rows[-1]))
    values = np.array(rows)
    print("orders between the two smallest spacings:",
          np.round(np.log2(values[1, 1:] / values[0, 1:]), 3))
    RESULTS["mass"] = rows


# =============================================================================
# Part 6. Expansion in the regulator mass.
# =============================================================================

def regulator_shift(mass, d, k_max=3000):
    """log R(M) − log R for configuration II, without cancellation.

    1 − g(x) = ∫ y/(1+y) du,  y = u(1−u) x²,  x = 2π|k|/M.
    """
    node, weight = np.polynomial.legendre.leggauss(80)
    s = (1.0 - node ** 2) / 4.0
    grid = np.linspace(np.log(1e-4), np.log(1e6), 20001)
    y = np.outer(np.exp(2.0 * grid), s)
    table = (y / (1.0 + y)) @ (weight / 2.0)
    power = np.abs(np.fft.fft2(PHI)) ** 2
    k = np.arange(-k_max, k_max + 1)
    w_sq = squared_transform(k / 3.0, d)
    total = 0.0
    for index, k_1 in enumerate(k):
        k_sq = float(k_1) ** 2 + k.astype(float) ** 2
        value = power[k_1 % 3, k % 3] * w_sq[index] * w_sq
        if k_1 == 0:
            k_sq[k_max] = 1.0
            value[k_max] = 0.0
        log_x = 0.5 * np.log(k_sq) + np.log(2.0 * np.pi / mass)
        total += np.sum(value / k_sq * np.exp(np.interp(log_x, grid, np.log(table))))
    return float(G_COUPLING * total)


def cell_integrals():
    """∫F², Σ over walls ∫[F]², and the corner number E, for w = 1."""
    h = 1.0 / 3.0

    def correlation(i, j):
        # Autocorrelation of F at the lattice vector (ih, jh).
        return 9.0 * np.sum(PHI * np.roll(np.roll(PHI, -i, 0), -j, 1))
    centre = correlation(0, 0)
    side = correlation(1, 0) + correlation(0, 1)
    walls = 2.0 * (2.0 * centre - side) / h
    corner = 0.5 * (correlation(1, 1) + correlation(1, -1)) - side + centre
    return centre, walls, corner / h ** 2


def run_termination():
    """Table 5: three terms against the exact value."""
    square, walls, corner = cell_integrals()
    print("\nTable 5. int F^2 = %.10f  J = %.10f  E = %.10f" % (square, walls, corner))
    rows = []
    # The omitted modes |k| > k_max contribute at most of order 1/(M² k_max).
    for mass in (6, 9, 12, 18, 24):
        exact = regulator_shift(mass, None, 4000)
        three = SUM_Q2 / (4.0 * np.pi) * (square / (6.0 * mass ** 2)
                                          - 3.0 * np.pi * walls / (256.0 * mass ** 3)
                                          + 2.0 * corner / (15.0 * np.pi * mass ** 4))
        rows.append((mass, exact, three, exact / three - 1.0, np.exp(-2.0 * mass / 3.0)))
        print("M %2d  exact %.10e  three terms %.10e  relative difference %.2e  "
              "exp(-2Mh) %.2e" % rows[-1])
    RESULTS["cell_integrals"] = [square, walls, corner]
    RESULTS["termination"] = rows


def one_dimensional_moments(w_sq, orders, scale):
    """Σ over k ≡ r (mod 3) of |ŵ(k/3)|² (k/scale)^(2j), both signs of k."""
    k = np.arange(len(w_sq))
    table = np.zeros((orders + 1, 3))
    for j in range(orders + 1):
        term = w_sq * (k / scale) ** (2 * j)
        for r in range(3):
            table[j, r] = np.sum(term[k % 3 == r])
            table[j, r] += np.sum(term[(k % 3 == (3 - r) % 3) & (k > 0)])
    return table


def series_constants(d):
    """Ramp width ℓ, exponent c, and the product g T A of the prediction."""
    width = d / 3.0
    decay = 4.0 * np.sqrt(np.pi * width)
    tail = 4.0 * (d / (1.0 - 3.0 * d)) ** 2 * np.e ** 2 * np.pi
    tail *= (2.0 * np.pi * width) ** -1.5
    return width, decay, tail


def log_beta(n):
    """log of (n!)²/(2n+1)!"""
    return 2.0 * lgamma(n + 1) - lgamma(2 * n + 2)


def coefficients(d, orders=25, k_max=100000, scale=1000.0):
    """log|a_n| from the lattice sum and from the asymptotic formula."""
    width, decay, tail = series_constants(d)
    power = np.abs(np.fft.fft2(PHI)) ** 2
    w_sq = squared_transform(np.arange(k_max + 1) / 3.0, d)
    table = one_dimensional_moments(w_sq, orders, scale)
    transverse = (power.sum(axis=0) @ table[0] + power.sum(axis=1) @ table[0]) / 3.0
    rows = []
    for n in range(1, orders + 1):
        moment = 0.0
        for j in range(n):
            moment += comb(n - 1, j) * table[j] @ power @ table[n - 1 - j]
        common = np.log(G_COUPLING) + log_beta(n) + 2.0 * n * np.log(2.0 * np.pi)
        exact = common + (2 * n - 2) * np.log(scale) + np.log(moment)
        predicted = np.nan
        if n >= 2:
            predicted = common + np.log(4.0 * transverse * tail)
            predicted += lgamma(4 * n - 5) - (4 * n - 5) * np.log(decay)
        rows.append((n, float(exact / np.log(10.0)), float(np.exp(exact - predicted))))
    first = 10.0 ** rows[0][1]
    # Half of the smallest term, by Stirling's formula.
    constant = 0.5 * G_COUPLING * 4.0 * transverse * tail
    constant *= np.pi ** 3.5 / (2.0 * np.sqrt(2.0)) * np.sqrt(width) / first
    return rows, float(constant), w_sq


def radial_weights(w_sq, k_max=9000, bins=6000):
    """Weights Σ|F_k|²/|k|² collected in narrow bins of log|k|."""
    power = np.abs(np.fft.fft2(PHI)) ** 2
    flip = [0, 2, 1]
    power = (power + power[flip] + power[:, flip] + power[np.ix_(flip, flip)]) / 4.0
    k = np.arange(k_max + 1)
    copies = np.where(k == 0, 1.0, 2.0)
    step = np.log(1.5 * k_max) / bins
    weight = np.zeros(bins)
    position = np.zeros(bins)
    for i in k:
        k_sq = float(i) ** 2 + k.astype(float) ** 2
        value = copies[i] * copies * w_sq[i] * w_sq[:k_max + 1] * power[i % 3, k % 3]
        if i == 0:
            k_sq[0] = 1.0
            value[0] = 0.0
        value = value / k_sq
        log_k = 0.5 * np.log(k_sq)
        index = np.minimum((log_k / step).astype(int), bins - 1)
        weight += np.bincount(index, value, bins)
        position += np.bincount(index, value * log_k, bins)
    used = weight > 0.0
    return np.exp(position[used] / weight[used]), weight[used]


def best_truncation(d, constant, w_sq, masses):
    """Smallest error over the number of terms, relative to the full shift."""
    width = d / 3.0
    k, weight = radial_weights(w_sq)
    node, node_weight = np.polynomial.legendre.leggauss(80)
    s = (1.0 - node ** 2) / 4.0
    rows = []
    for mass in masses:
        y = np.outer((2.0 * np.pi * k / mass) ** 2, s)
        errors = []
        for terms in range(16):
            inner = (y ** (terms + 1) / (1.0 + y)) @ (node_weight / 2.0)
            errors.append(np.sum(weight * inner))
        errors = np.array(errors) / errors[0]
        best = int(np.argmin(errors))
        root = np.sqrt(width * mass)
        law = constant / root ** 2 * np.exp(-4.0 * root)
        rows.append((mass, float(root), best, float(errors[best]), float(law)))
    return rows


def run_series():
    """Table 6, for the smooth profile and for d*."""
    for name, d in (("smooth", COLLAR), ("star", D_STAR)):
        rows, constant, w_sq = coefficients(d)
        print("\nTable 6. Profile %s, d = %.6f, C = %.4f" % (name, d, constant))
        for n in (2, 5, 10, 15, 20, 25):
            print("n %2d  log10|a_n| %.3f  ratio to prediction %.4f" % rows[n - 1])
        masses = (24, 48, 96, 200, 400, 800, 1600, 3200, 6400)
        if name == "star":
            masses = (24, 48, 96, 200, 400, 800, 1600)
        truncation = best_truncation(d, constant, w_sq, masses)
        for row in truncation:
            print("M %4d  sqrt(lM) %.3f  terms %2d  error %.3e  law %.3e" % row)
        RESULTS["series_" + name] = {"C": constant, "coefficients": rows,
                                     "truncation": truncation}


# =============================================================================
# Part 7. Figures.
# =============================================================================

COLOURS = ("#222222", "#B34700", "#0072B2", "#7A3E9D")
MARKERS = ("s", "o", "^", "D")
LABELS = ("constant", "smooth, d = 0.05", r"$d_*$  (c = 0)", r"$d_{rec}$  (c = $\pi^2/3$)")


def style():
    """Common look of the three figures."""
    plt.rcParams.update({"font.size": 9, "axes.spines.top": False,
                         "axes.spines.right": False, "legend.frameon": False,
                         "legend.fontsize": 8, "savefig.dpi": 300})


def finish(figure, axes, name):
    """Panel letters and output."""
    for axis, letter in zip(axes, "ab"):
        axis.set_title(letter, loc="left", fontweight="bold")
    figure.savefig(OUTPUT / name)


def draw_profiles():
    """Figure 1: the profiles and the constant c."""
    figure, axes = plt.subplots(1, 2, figsize=(6.6, 2.9), layout="constrained")
    s = np.linspace(0.0, 1.0, 1001)
    lines = ("-", "-", "--", "-.")
    for (_, d), colour, line, label in zip(PROFILES, COLOURS, lines, LABELS):
        w = np.ones_like(s) if d is None else smooth_profile(s, d)
        axes[0].plot(s, w, line, color=colour, label=label)
    axes[0].set_xlabel("position in the cell, s")
    axes[0].set_ylabel("profile w(s)")
    axes[0].set_ylim(0.0, 4.6)
    axes[0].legend(loc="upper center", ncols=2, columnspacing=1.0)
    grid, curve = RESULTS["curve"]
    axes[1].plot(grid, curve, color="#222222")
    points = ((COLLAR, 1, "d = 0.05"), (D_STAR, 2, r"$d_* = %.4f$" % D_STAR),
              (D_REC, 3, r"$d_{rec} = %.4f$" % D_REC))
    for d, i, text in points:
        value = profile_constant(d)
        axes[1].plot(d, value, MARKERS[i], color=COLOURS[i], ms=6)
        # Labels stay clear of the curve and of the line c = 0.
        offset, side = ((9, -11), "left")
        if i == 3:
            offset, side = ((-8, 6), "right")
        axes[1].annotate(text, (d, value), xytext=offset, ha=side,
                         textcoords="offset points", color=COLOURS[i])
    axes[1].axhline(0.0, color="#999999", lw=0.7, zorder=0)
    axes[1].set_xlim(0.0, 0.25)
    axes[1].set_ylim(-3.8, 5.6)
    axes[1].set_xlabel("collar d")
    axes[1].set_ylabel(r"$c[w_d]$")
    finish(figure, axes, "p4_fig1_profiles.png")


def draw_orders():
    """Figure 2: recovery of a known field, and the boson mass."""
    figure, axes = plt.subplots(1, 2, figsize=(6.6, 3.3), layout="constrained")
    recovery = np.array(RESULTS["recovery"])
    for i in range(4):
        axes[0].loglog(1.0 / recovery[:, 0], np.abs(recovery[:, i + 1]), MARKERS[i] + "-",
                       color=COLOURS[i], ms=4, label=LABELS[i])
    axes[0].set_xticks([1 / 32, 1 / 16, 1 / 8, 1 / 4], ["1/32", "1/16", "1/8", "1/4"])
    axes[0].set_xlabel("lattice spacing a")
    axes[0].set_ylabel(r"relative error of $\log R$")
    mass = np.array(RESULTS["mass"])
    for i in range(3):
        axes[1].loglog(mass[:, 0], mass[:, i + 1], MARKERS[i] + "-", color=COLOURS[i],
                       ms=4, label=LABELS[i])
    axes[1].set_xticks([0.125, 0.25, 0.5, 1.0], ["1/8", "1/4", "1/2", "1"])
    axes[1].set_xlabel(r"$m_0a$")
    axes[1].set_ylabel(r"$m/m_0-1$")
    for axis in axes:
        axis.minorticks_off()
        axis.legend(loc="upper center", bbox_to_anchor=(0.5, -0.24), ncols=2,
                    columnspacing=1.0)
    finish(figure, axes, "p4_fig2_orders.png")


def draw_series():
    """Figure 3: large-order behaviour and best truncation."""
    figure, axes = plt.subplots(1, 2, figsize=(6.6, 2.9), layout="constrained")
    names = (("smooth", 1), ("star", 2))
    for name, i in names:
        data = RESULTS["series_" + name]
        rows = data["coefficients"][1:]
        axes[0].plot([r[0] for r in rows], [r[2] for r in rows], MARKERS[i] + "-",
                     color=COLOURS[i], ms=4, label=LABELS[i])
        root = np.array([r[1] for r in data["truncation"]])
        axes[1].semilogy(root, [r[3] for r in data["truncation"]], MARKERS[i],
                         color=COLOURS[i], ms=5, label=LABELS[i])
        line = np.linspace(root.min(), root.max(), 200)
        axes[1].semilogy(line, data["C"] / line ** 2 * np.exp(-4.0 * line), ":",
                         color=COLOURS[i], lw=1.2)
    axes[0].axhline(1.0, color="#777777", lw=0.8)
    axes[0].set_ylim(0.0, 2.6)
    axes[0].set_xlabel("order n")
    axes[0].set_ylabel(r"$|a_n|$ / formula")
    axes[0].legend(loc="lower right")
    axes[1].set_xlabel(r"$\sqrt{\ell M}$")
    axes[1].set_ylabel("smallest relative error")
    axes[1].legend(loc="upper right")
    finish(figure, axes, "p4_fig3_series.png")


if __name__ == "__main__":
    RUN_TABLES = True
    RUN_FIGURES = True
    if RUN_TABLES:
        run_constants()
        run_difference()
        run_recovery()
        run_mass()
        run_termination()
        run_series()
        (OUTPUT / "p4_results.json").write_text(json.dumps(RESULTS, indent=1, default=float))
    if RUN_FIGURES and RUN_TABLES:
        style()
        draw_profiles()
        draw_orders()
        draw_series()
        plt.show()
\end{lstlisting}

\section{Code: fermion cutoff (\texttt{p4\_truncation.py})}
\begin{lstlisting}
# =============================================================================
#                         AD MAJOREM GLORIAM DEI
#                     PER MATHEMATICAM AD VERITATEM
# =============================================================================
#
#   Title          : Fermion cutoff errors for four reconstruction profiles
#   File           : p4_truncation.py
#   Author         : Dr. Pedro J. Cáceres
#   Email          : pedrocaceres@pedrocaceres.ai
#   Website        : https://pedrocaceres.ai
#
#   Created        : 24 December 2026
#   Last Modified  : 24 December 2026
#   Version        : 1.0.0
#   Status         : Scientific Research
#   Language       : Python 3
#
#   Copyright (c) 2026 Dr. Pedro J. Cáceres. All rights reserved.
#
# =============================================================================
"""
Fermion cutoff errors for four reconstruction profiles, and the check of the
quadratic order against all singular values.

MATHEMATICAL FOUNDATION
-----------------------
D = π_x + iπ_y with π = p + qA on the torus of side 2π, D†D = π² + qF.
λ_K are the eigenvalues of P_K D†D P_K and ν_K those of (P_K D P_K)†(P_K D P_K).
For F constant in each cell (hexagon:2612.03497)
    λ_K − λ = q² ∮ [F]² |ψ|² dl / (3π (K+½)³) + ...
and the wall term is absent from ν_K at leading order.

NUMERICAL EXPERIMENTS
---------------------
run_complete    : Section 7, R(K = 20, M = 24) from all singular values and from
                  the quadratic order.
run_eigenvalues : Table 7, median errors of λ_K and ν_K, five levels, q = 3, 4, 5.

INPUTS AND OUTPUTS
------------------
Input  : p4_reconstruction_profile.py in the same folder.
Output : p4_truncation.csv

USAGE
-----
python p4_truncation.py

LIMITATIONS
-----------
One configuration, zero flux. The reference values are ν_K at K = 120.
"""

import csv
from pathlib import Path

import numpy as np
from scipy.fft import fft2
from scipy.fft import ifft2
from scipy.fft import next_fast_len
from scipy.linalg import svdvals
from scipy.sparse.linalg import LinearOperator
from scipy.sparse.linalg import lobpcg

import p4_reconstruction_profile as p4

OUTPUT = Path(__file__).resolve().parent
CHARGES = (3, 4, 5)
# Constant parts of the gauge potential (torons) of configuration II.
TORON_X = -0.15625
TORON_Y = 0.09375
# Number of eigenvalues compared, and block size of the eigensolver.
LEVELS = 5
BLOCK = 9
# Cutoffs in blocks of three, one period of the interference between walls.
CUTOFF_BLOCKS = ((8, 9, 10), (14, 15, 16), (20, 21, 22),
                 (30, 31, 32), (44, 45, 46), (59, 60, 61))
REFERENCE_CUTOFF = 120
# Largest Fourier index of the background, and grid used to form |A|².
Q_MAX = 700
GRID = 2160


# =============================================================================
# Part 1. Background field on the torus of side 2π.
# =============================================================================

def curvature(q_max, profile, background_cutoff=None):
    """Fourier coefficients of F for unit charge, F_2π = F_unit / (2π)²."""
    q = np.arange(-q_max, q_max + 1)
    lattice = np.fft.fft2(p4.PHI)[np.ix_(q % 3, q % 3)]
    # The phase places the origin at the corner of the cell.
    factor = p4.amplitude(q / 3, profile) * np.exp(-1j * np.pi * q / 3)
    f = lattice * np.outer(factor, factor) / (4.0 * np.pi ** 2)
    if background_cutoff is not None:
        keep = np.abs(q) <= background_cutoff
        f = f * np.outer(keep, keep)
    return q, f


def potential(q, f):
    """Transverse gauge: (A_x, A_y) = i (k_y, −k_x) F_k / |k|²."""
    k_sq = (q[:, None] ** 2 + q[None, :] ** 2).astype(float)
    centre = len(q) // 2
    k_sq[centre, centre] = 1.0
    a_x = 1j * q[None, :] * f / k_sq
    a_y = -1j * q[:, None] * f / k_sq
    # The constant part (torons) is included in the momenta.
    a_x[centre, centre] = 0.0
    a_y[centre, centre] = 0.0
    return a_x, a_y


def momenta(cutoff, charge):
    """Antiperiodic momenta shifted by the torons, n + 1/2 + q h."""
    n = np.arange(-cutoff, cutoff + 1)
    p_x = (n + 0.5 + charge * TORON_X)[:, None]
    p_y = (n + 0.5 + charge * TORON_Y)[None, :]
    return n, p_x, p_y


def background(profile):
    """F, A_x, A_y and |A|² for the matrix-free solver."""
    q, f = curvature(Q_MAX, profile)
    a_x, a_y = potential(q, f)
    place = np.ix_(q % GRID, q % GRID)
    square = np.zeros((GRID, GRID))
    for coefficient in (a_x, a_y):
        padded = np.zeros((GRID, GRID), complex)
        padded[place] = coefficient
        square = square + np.real(ifft2(padded) * GRID ** 2) ** 2
    return f, a_x, a_y, (fft2(square) / GRID ** 2)[place]


# =============================================================================
# Part 2. Eigenvalues in the two orders of truncation.
# =============================================================================

def lowest_levels(cutoff, charge, field, order, start=None):
    """Lowest eigenpairs of P D†D P (order 'lam') or (PDP)†(PDP) ('nu')."""
    f, a_x, a_y, a_sq = field
    # More than 4K points per direction make every product exact.
    size = next_fast_len(4 * cutoff + 2)
    q = np.arange(-2 * cutoff, 2 * cutoff + 1)
    window = slice(Q_MAX - 2 * cutoff, Q_MAX + 2 * cutoff + 1)

    def to_grid(coefficient):
        padded = np.zeros((size, size), complex)
        padded[np.ix_(q % size, q % size)] = coefficient[window, window]
        return np.real(ifft2(padded)) * size ** 2

    n, p_x, p_y = momenta(cutoff, charge)
    modes = len(n)
    p_sq = p_x ** 2 + p_y ** 2
    place = np.ix_(n % size, n % size)
    field_x = charge * to_grid(a_x)
    field_y = charge * to_grid(a_y)
    scalar = to_grid(charge ** 2 * a_sq + charge * f)

    def to_space(v):
        padded = np.zeros((v.shape[0], size, size), complex)
        padded[:, place[0], place[1]] = v
        return ifft2(padded, workers=-1)

    def to_modes(u):
        return fft2(u, workers=-1)[:, place[0], place[1]]

    def apply(x):
        v = x.reshape(modes * modes, -1).T.reshape(-1, modes, modes)
        if order == "lam":
            # D†D = p² + 2qA·p + q²|A|² + qF, because div A = 0.
            w = scalar * to_space(v)
            w = w + 2.0 * field_x * to_space(p_x * v)
            w = w + 2.0 * field_y * to_space(p_y * v)
            out = p_sq * v + to_modes(w)
        else:
            # The projection acts between D and D†.
            u = (p_x + 1j * p_y) * v
            u = u + to_modes((field_x + 1j * field_y) * to_space(v))
            out = (p_x - 1j * p_y) * u
            out = out + to_modes((field_x - 1j * field_y) * to_space(u))
        return out.reshape(-1, modes * modes).T

    diagonal = 1.0 / (p_sq + 0.3).ravel()

    def precondition(x):
        return diagonal[:, None] * x.reshape(modes * modes, -1)

    shape = (modes ** 2, modes ** 2)
    operator = LinearOperator(shape, matvec=apply, matmat=apply, dtype=complex)
    inverse = LinearOperator(shape, matvec=precondition, matmat=precondition,
                             dtype=complex)
    if start is None:
        guess = np.zeros((modes ** 2, BLOCK), complex)
        guess[np.argsort(p_sq.ravel())[:BLOCK], range(BLOCK)] = 1.0
        noise = np.random.default_rng(1).normal(size=guess.shape)
        guess = guess + 0.01 * noise * diagonal[:, None]
    else:
        # Restrict or extend the eigenvectors of another cutoff.
        old_cutoff, old = start
        common = min(cutoff, old_cutoff)
        old = old.T.reshape(BLOCK, 2 * old_cutoff + 1, 2 * old_cutoff + 1)
        new = np.zeros((BLOCK, modes, modes), complex)
        to = slice(cutoff - common, cutoff + common + 1)
        fro = slice(old_cutoff - common, old_cutoff + common + 1)
        new[:, to, to] = old[:, fro, fro]
        guess = new.reshape(BLOCK, -1).T
    values, vectors = lobpcg(operator, guess, M=inverse, tol=1e-8,
                             maxiter=300, largest=False)
    index = np.argsort(values)
    return values[index], vectors[:, index]


def wall_term(cutoff, charge, vectors):
    """q² ∮ [F]² |ψ|² dl / (3π (K+½)³) for the piecewise constant profile."""
    width = 2.0 * np.pi / 3.0
    node, weight = np.polynomial.legendre.leggauss(14)
    weight = weight * width / 2.0
    n = np.arange(-cutoff, cutoff + 1)
    f_cell = charge * 9.0 * p4.PHI / (4.0 * np.pi ** 2)
    corners = width * np.arange(3)
    nodes = ((node + 1.0) / 2.0 * width + corners[:, None]).ravel()
    at_wall = np.exp(1j * np.outer(corners, n)) / (2.0 * np.pi)
    at_node = np.exp(1j * np.outer(nodes, n))
    jump_x = f_cell - np.roll(f_cell, 1, 0)
    jump_y = f_cell - np.roll(f_cell, 1, 1)
    result = np.zeros(LEVELS)
    for level in range(LEVELS):
        psi = vectors[:, level].reshape(len(n), len(n))
        vertical = np.abs(at_wall @ psi @ at_node.T) ** 2
        vertical = vertical.reshape(3, 3, 14) @ weight
        horizontal = np.abs(at_node @ psi @ at_wall.T) ** 2
        horizontal = np.einsum("ipj,p->ij", horizontal.reshape(3, 14, 3), weight)
        result[level] = np.sum(jump_x ** 2 * vertical)
        result[level] += np.sum(jump_y ** 2 * horizontal)
    return result / (3.0 * np.pi * (cutoff + 0.5) ** 3)


def run_eigenvalues():
    """Median errors of λ_K and ν_K for the four profiles."""
    rows = []
    print("\nEigenvalue errors, median over 5 levels and charges 3, 4, 5")
    print("profile     K   lam_K-lam   |nu_K-lam|   wall term   lam error/wall")
    for name, profile in p4.PROFILES:
        field = background(profile)
        store = {}
        for charge in CHARGES:
            _, coarse = lowest_levels(20, charge, field, "nu")
            # ν at the reference cutoff has no wall term and serves as exact.
            exact, fine = lowest_levels(REFERENCE_CUTOFF, charge, field, "nu",
                                        (20, coarse))
            start = (REFERENCE_CUTOFF, fine)
            for block in CUTOFF_BLOCKS:
                parts = []
                for cutoff in block:
                    lam, vec = lowest_levels(cutoff, charge, field, "lam", start)
                    nu, _ = lowest_levels(cutoff, charge, field, "nu", start)
                    parts.append((lam[:LEVELS] - exact[:LEVELS],
                                  nu[:LEVELS] - exact[:LEVELS],
                                  wall_term(cutoff, charge, vec)))
                store[charge, block] = np.mean(parts, axis=0)
        for block in CUTOFF_BLOCKS:
            joined = np.concatenate([store[c, block] for c in CHARGES], axis=1)
            lam_error, nu_error, wall = joined
            row = (name, block[1], np.median(lam_error),
                   np.median(np.abs(nu_error)), np.median(wall),
                   np.median(lam_error / wall), np.min(lam_error / wall),
                   np.max(lam_error / wall))
            rows.append(row)
            print("%-19s %3d   %.3e   %.3e   %.3e   %.3f [%.3f, %.3f]" % row)
    save("p4_truncation.csv",
         "profile,K,lam_error,nu_error,wall_term_jump_profile,"
         "ratio_median,ratio_min,ratio_max", rows)
    return rows


# =============================================================================
# Part 3. Determinant ratio at finite K and M.
# =============================================================================

def complete_ratio(cutoff, mass, profile, background_cutoff=None):
    """R_PV from all singular values of the truncated Weyl matrices."""
    m_sq = (mass / (2.0 * np.pi)) ** 2
    q, f = curvature(2 * cutoff, profile, background_cutoff)
    a_x, a_y = potential(q, f)
    total = 0.0
    for charge in CHARGES:
        n, p_x, p_y = momenta(cutoff, charge)
        free = (p_x + 1j * p_y).ravel()
        i, j = np.meshgrid(n, n, indexing="ij")
        i = i.ravel()
        j = j.ravel()
        matrix = charge * (a_x + 1j * a_y)[i[:, None] - i + 2 * cutoff,
                                           j[:, None] - j + 2 * cutoff]
        matrix[np.diag_indices(len(i))] += free
        s_sq = svdvals(matrix) ** 2
        flat = np.abs(free) ** 2
        total += 0.5 * np.sum(np.log(s_sq / (s_sq + m_sq)))
        total -= 0.5 * np.sum(np.log(flat / (flat + m_sq)))
    return np.exp(total)


def correlation(u, v, cutoff):
    """C(q) = Σ_k u_k v_(k−q) over modes in the box, |q| ≤ 2K."""
    size = next_fast_len(4 * cutoff + 2)
    r = np.arange(-2 * cutoff, 2 * cutoff + 1)
    product = fft2(u, (size, size), workers=-1)
    product = product * np.conj(fft2(np.conj(v), (size, size), workers=-1))
    return ifft2(product, workers=-1)[np.ix_(r % size, r % size)]


def quadratic_log_ratio(cutoff, masses, profile):
    """log R(K, M) at second order in the field, D truncated before squaring."""
    q, f = curvature(2 * cutoff, profile)
    a_x, a_y = potential(q, f)
    a = a_x + 1j * a_y
    b = a_x - 1j * a_y
    result = np.zeros(len(masses))
    for charge in CHARGES:
        _, p_x, p_y = momenta(cutoff, charge)
        d = p_x + 1j * p_y
        d_sq = np.abs(d) ** 2
        # log|det PDP| = −½ Re Σ_q a_q a_(−q) Σ_k 1/(d_k d_(k−q)).
        massless = np.sum(a * a[::-1, ::-1] * correlation(1.0 / d, 1.0 / d, cutoff))
        massless = -0.5 * np.real(massless)
        for index, mass in enumerate(masses):
            s = 1.0 / (d_sq + (mass / (2.0 * np.pi)) ** 2)
            # Tr S X S X with X = D0†V + V†D0.
            loop = np.sum(np.abs(a) ** 2 * correlation(s * d_sq, s, cutoff).real)
            loop += np.sum(np.abs(b) ** 2 * correlation(s, s * d_sq, cutoff).real)
            mixed = correlation(s * np.conj(d), s * np.conj(d), cutoff)
            loop += 2.0 * np.real(np.sum(a * np.conj(b) * mixed))
            # Tr S V†PV, with the projection between V† and V.
            contact = np.sum(np.abs(a) ** 2
                             * correlation(np.ones_like(s), s, cutoff).real)
            massive = 0.5 * (contact - 0.5 * loop)
            result[index] += charge ** 2 * (massless - massive)
    return result


def run_complete():
    """Complete calculation and quadratic order at K = 20, M = 24."""
    print("\nR at K = 20, M = 24")
    for name, profile in p4.PROFILES:
        full = complete_ratio(20, 24, profile)
        second = np.exp(quadratic_log_ratio(20, (24,), profile)[0])
        limit = np.exp(p4.log_ratio(p4.PHI, profile))
        print("%-20s singular values %.7f   quadratic %.7f   K, M -> inf %.9f"
              % (name, full, second, limit))
    print("with background cutoff 6, smooth: %.6f (published 0.925381)"
          % complete_ratio(20, 24, p4.COLLAR, 6))


# =============================================================================
# Part 4. Output.
# =============================================================================

def save(name, header, rows):
    """Write one table as CSV."""
    with open(OUTPUT / name, "w", newline="", encoding="utf-8") as handle:
        writer = csv.writer(handle)
        writer.writerow(header.split(","))
        writer.writerows(rows)


if __name__ == "__main__":
    RUN_COMPLETE = True
    RUN_EIGENVALUES = True
    if RUN_COMPLETE:
        run_complete()
    if RUN_EIGENVALUES:
        run_eigenvalues()
\end{lstlisting}
\end{document}